\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\DisableLigatures[f,-]{encoding = T1, family = tt*}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage{xurl}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{moatblue}{HTML}{006BA4}
\definecolor{moatfill}{HTML}{DCEBF5}
\definecolor{moatplum}{HTML}{5B3A82}
\definecolor{moatplumfill}{HTML}{EEE7F5}
\definecolor{moatverm}{HTML}{D55E00}
\definecolor{moatvermfill}{HTML}{FBECE2}
\definecolor{midgray}{HTML}{6E757C}

\newcommand{\papertitle}{Exact Dilute Ground-State Energy and Contact Law\\[0.14em]
  for Square-Lattice Moat-Band Bosons}
\newcommand{\pdfpapertitle}{Exact Dilute Ground-State Energy and Contact Law for Square-Lattice Moat-Band Bosons}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 27, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Canonical thermodynamic limit, exact three-term dilute ground-state energy expansion, and universal on-site pair density of two-dimensional square-lattice moat-band bosons},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.32\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.18\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.35\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}

\numberwithin{equation}{section}
\renewcommand{\arraystretch}{1.15}
\newtheoremstyle{moatthm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{moatrem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{moatthm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{moatrem}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.44\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{8.5mm}%
    \setlength{\rightmargin}{8.5mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.05}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.34\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathrm d}
\newcommand{\half}{\tfrac{1}{2}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ip}[2]{\langle #1, #2\rangle}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\BZ}{\Omega_{\mathrm{BZ}}}
\newcommand{\Moat}{\mathcal M}
\newcommand{\Iconst}{\mathcal I}
\newcommand{\Bconst}{\mathcal B}
\newcommand{\Fock}{\mathcal F}
\newcommand{\Res}{\mathcal R}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{13.8pt}{18.2pt}\selectfont\papertitle\par}
  \vspace{0.58\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.12\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.14\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
Two-dimensional bosons whose single-particle dispersion attains its minimum along a closed one-dimensional contour with quadratic growth normal to the contour (a moat band) exhibit a divergent band-edge density of states, placing them outside the Schick--Popov regime \(4\pi n^2/\log(1/n)\) of ordinary two-dimensional dilute Bose gases. For bosons on the periodic square lattice with the moat dispersion \(\varepsilon_\gamma(q) = \gamma(\cos q_1 + \cos q_2 - 1)^2\) (\(\gamma > 0\)) and either untruncated on-site repulsion \((\gamma u/2)\sum_x n_x(n_x - 1)\) (\(u > 0\)) or the hard-core constraint (\(n_x \le 1\), \(1/u = 0\)), we prove that the canonical thermodynamic ground-state energy per site \(e_u(n)\) exists uniquely for all \(n \in (0, 1)\) and obeys, in the subsequent dilute limit \(n \downarrow 0\) with \(\ell = \log(1/n)\), the exact three-term expansion
\[
  e_u(n) = \frac{\gamma\, n^{5/2}}{\Iconst\sqrt{\ell + \log\ell + 2\Bconst/\Iconst + \Iconst C_D/u + o(1)}}.
\]
Here \(\Iconst, C_D > 0\) are explicit contour integrals along the moat and \(\Bconst\) is a universal variational constant determined by renormalized two-body scattering and three- and four-body response along the contour. In this square-lattice moat band, the density exponent softens from the ordinary two-dimensional \(n^2\) law to \(n^{5/2}\) with square-root logarithmic suppression, and all coupling dependence through these three orders is pushed to third order: both the leading amplitude \(\gamma/\Iconst\) and the iterated logarithm \(\log\ell\) coincide identically between arbitrarily weak finite repulsion and hard-core bosons. A central mechanism on the lower-bound side is that low-energy hard-core states concentrate almost all particle weight into four small neighborhoods of the axial moat points \((\pm\pi/2, 0)\) and \((0, \pm\pi/2)\), while a multi-occupancy sector decomposition bounds the energy of any untruncated finite-\(u\) state from below by a hard-core state of \(M \le N\) particles coupled to a contact field. From the coupling shift \(\Iconst C_D/u\) we deduce an unconditional finite-volume contact law: for every fixed \(u > 0\) and arbitrary families of finite-volume ground states, without assuming uniqueness, differentiability of \(e_u(n)\), or a fixed-density thermodynamic pair limit, the thermodynamic \(\limsup\) of the normalized deviation of the per-site ordered-pair density from \((C_D/u^2)\,n^{5/2}\ell^{-3/2}\) vanishes as \(n \downarrow 0\). Thus even arbitrarily weak repulsion induces strong dynamic hard-core avoidance, suppressing on-site pairs far below the uniform-condensate \(n^2\) scale and reducing the interaction energy to an \(O(1/(u\ell))\) fraction of \(e_u(n)\). These asymptotics do not by themselves establish or exclude Bose--Einstein condensation, fragmentation, or a Bose-metal ground state. The formal counterparts of our main theorems and finite-volume bounds are mechanically verified in Lean~4.36.0.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

A moat band is a two-dimensional single-particle dispersion whose minimum lies along a closed one-dimensional contour in momentum space. Such bands arise in synthetic Rashba spin-orbit-coupled ultracold gases~\cite{Gopalakrishnan2011,Sedrakyan2012}, frustrated lattice boson models~\cite{Sedrakyan2014}, and Floquet-driven optical lattices~\cite{Sedrakyan2015b}, with a nearly degenerate moat ring realized experimentally in a periodically driven checkerboard lattice~\cite{Bracamontes2022}. Because the dispersion grows quadratically normal to the contour, the low-energy density of states diverges as \(\varepsilon^{-1/2}\) at the band edge~\cite{Sedrakyan2014,SurYang2019}, amplifying infrared fluctuations and destabilizing naive mean-field condensation. Competing theoretical proposals range from plane-wave and stripe condensates in quasi-two-dimensional~\cite{Wang2010} and three-dimensional~\cite{Ozawa2012} spin-orbit-coupled gases, single-momentum states selected by order by disorder~\cite{Barnett2012}, and finite-volume fragmented condensates at opposite momenta~\cite{Gopalakrishnan2011}, to strongly correlated composite-fermion liquids~\cite{Sedrakyan2012,Sedrakyan2014} and gapless Bose-surface metals~\cite{SurYang2019,Lake2021}.

Even before resolving the symmetry or topological order of the ground state, a fundamental question is the exact low-density equation of state. For an ordinary two-dimensional continuum Bose gas with kinetic operator \(-\Delta\) and repulsive short-range pair interactions of scattering length \(a\), the leading Schick--Popov law~\cite{Schick1971,Popov1972} was proved by Lieb and Yngvason~\cite{LiebYngvason2001}, and the expansion beyond leading order~\cite{ChernyShanenko2001,MoraCastin2009} was recently proved through the additive denominator constant by Fournais et al.~\cite{Fournais2024}, including the hard-core case:
\begin{equation}\label{eq:intro-ordinary-2d}
  e^{\mathrm{2D}}(n) = \frac{4\pi n^2}{\ell + \log\ell + c_0(a) + o(1)},
  \qquad \ell = \log(1/n).
\end{equation}
Here the scattering length \(a\) shifts \(c_0(a)\) inside the logarithmic denominator while leaving the \(n^2/\ell\) leading scale and the relative \(-\ell^{-1}\log\ell\) correction intact (in contrast to three dimensions, where the leading energy density is proportional to \(a n^2\)~\cite{LiebYngvason1998,LiebSeiringerSolovejYngvason2005} with a Lee--Huang--Yang correction of relative order \(\sqrt{n a^3}\)~\cite{LeeHuangYang1957,YauYin2009,FournaisSolovej2020}). For continuum moat rings, qualitatively different low-density laws have been proposed depending on the assumed ground state, including a chemical potential scaling as \(n^{3/2}\) in a composite-fermion analysis of Rashba bosons~\cite{Sedrakyan2012}, as \(n^2\) in a scattering analysis of isotropic synthetic dispersions~\cite{Kolomeisky2018}, and an energy per particle of order \(n^2\log^2 n\) in variational studies of a uniform chiral spin liquid~\cite{Sedrakyan2015b,WeiSedrakyan2023}.

In this paper, we establish the exact canonical thermodynamic limit and the sharp three-term dilute ground-state energy expansion for bosons on the periodic square lattice \(\Lambda_L = (\Z/L\Z)^2\) with the single-band moat Hamiltonian
\begin{equation}\label{eq:intro-H}
  H_{L,\gamma,u}
  = \gamma \sum_{x \in \Lambda_L} \bigl(g(a)_x\bigr)^\dagger g(a)_x
    + \frac{\gamma\, u_{\mathrm{str}}}{2} \sum_{x \in \Lambda_L} a_x^\dagger a_x^\dagger a_x a_x,
\end{equation}
where \(\gamma > 0\) sets the overall kinetic energy scale, \(a_x\) and \(a_x^\dagger\) are canonical untruncated bosonic annihilation and creation operators,
\begin{equation}\label{eq:intro-stencil}
  g(a)_x := \frac{1}{2}\bigl(a_{x+e_1} + a_{x-e_1} + a_{x+e_2} + a_{x-e_2}\bigr) - a_x
\end{equation}
is the five-point kinetic stencil whose Fourier symbol is \(g(q) = \cos q_1 + \cos q_2 - 1\) with single-particle dispersion \(\varepsilon_\gamma(q) = \gamma\,g(q)^2\), and the dimensionless interaction parameter \(u \in (0,\infty]\) covers both arbitrary finite on-site repulsion \(u = U_0/\gamma > 0\) (with \(u_{\mathrm{str}} := u\) and no upper cutoff on local site occupations) and the hard-core constraint \(n_x \le 1\) (denoted \(u = \infty\), with conventions \(u_{\mathrm{str}} := 0\) and \(1/u := 0\), restricting the state space to configurations obeying \(n_x \le 1\)). Notice that \(\varepsilon_\gamma(q) = 0\) precisely along the smooth closed moat contour
\begin{equation}\label{eq:intro-moat}
  \Moat := \bigl\{q = (q_1, q_2) \in [-\pi, \pi]^2 : \cos q_1 + \cos q_2 = 1\bigr\},
\end{equation}
which passes through the four axial points \((\pm\pi/2, 0)\) and \((0, \pm\pi/2)\) and the four diagonal points \((\pm\pi/3, \pm\pi/3)\) (Figure~\ref{fig:moat-geometry}). The same contour occurs as the set of spiral wave vectors in the classical square-lattice \(XY\) model~\cite{YanReuther2022,Gonzalez2024} at \(J_1=-1\), \(J_2=1/2\), \(J_3=1/4\).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.00,0.95) rectangle (7.60,7.55);

  \draw[midgray!45,densely dotted,line width=0.5pt] (1.00,4.25) -- (7.60,4.25);
  \draw[midgray!45,densely dotted,line width=0.5pt] (4.30,0.95) -- (4.30,7.55);
  \draw[midgray!35,dotted,line width=0.45pt] (1.00,0.95) -- (7.60,7.55);
  \draw[midgray!35,dotted,line width=0.45pt] (1.00,7.55) -- (7.60,0.95);

  \fill[moatfill,even odd rule]
    (6.140,4.250) -- (6.135,4.356) -- (6.119,4.461) -- (6.092,4.566) -- (6.056,4.670) -- (6.011,4.774) -- (5.958,4.877) -- (5.897,4.978) -- (5.829,5.078) -- (5.755,5.176) -- (5.677,5.272) -- (5.593,5.366) -- (5.506,5.456) -- (5.416,5.543) -- (5.322,5.627) -- (5.226,5.705) -- (5.128,5.779) -- (5.028,5.847) -- (4.927,5.908) -- (4.824,5.961) -- (4.720,6.006) -- (4.616,6.042) -- (4.511,6.069) -- (4.406,6.085) -- (4.300,6.090) -- (4.194,6.085) -- (4.089,6.069) -- (3.984,6.042) -- (3.880,6.006) -- (3.776,5.961) -- (3.673,5.908) -- (3.572,5.847) -- (3.472,5.779) -- (3.374,5.705) -- (3.278,5.627) -- (3.184,5.543) -- (3.094,5.456) -- (3.007,5.366) -- (2.923,5.272) -- (2.845,5.176) -- (2.771,5.078) -- (2.703,4.978) -- (2.642,4.877) -- (2.589,4.774) -- (2.544,4.670) -- (2.508,4.566) -- (2.481,4.461) -- (2.465,4.356) -- (2.460,4.250) -- (2.465,4.144) -- (2.481,4.039) -- (2.508,3.934) -- (2.544,3.830) -- (2.589,3.726) -- (2.642,3.623) -- (2.703,3.522) -- (2.771,3.422) -- (2.845,3.324) -- (2.923,3.228) -- (3.007,3.134) -- (3.094,3.044) -- (3.184,2.957) -- (3.278,2.873) -- (3.374,2.795) -- (3.472,2.721) -- (3.572,2.653) -- (3.673,2.592) -- (3.776,2.539) -- (3.880,2.494) -- (3.984,2.458) -- (4.089,2.431) -- (4.194,2.415) -- (4.300,2.410) -- (4.406,2.415) -- (4.511,2.431) -- (4.616,2.458) -- (4.720,2.494) -- (4.824,2.539) -- (4.927,2.592) -- (5.028,2.653) -- (5.128,2.721) -- (5.226,2.795) -- (5.322,2.873) -- (5.416,2.957) -- (5.506,3.044) -- (5.593,3.134) -- (5.677,3.228) -- (5.755,3.324) -- (5.829,3.422) -- (5.897,3.522) -- (5.958,3.623) -- (6.011,3.726) -- (6.056,3.830) -- (6.092,3.934) -- (6.119,4.039) -- (6.135,4.144) -- cycle
    (5.760,4.250) -- (5.756,4.338) -- (5.745,4.426) -- (5.726,4.513) -- (5.701,4.600) -- (5.669,4.686) -- (5.630,4.770) -- (5.585,4.853) -- (5.535,4.935) -- (5.479,5.014) -- (5.419,5.091) -- (5.355,5.166) -- (5.287,5.237) -- (5.216,5.305) -- (5.141,5.369) -- (5.064,5.429) -- (4.985,5.485) -- (4.903,5.535) -- (4.820,5.580) -- (4.736,5.619) -- (4.650,5.651) -- (4.563,5.676) -- (4.476,5.695) -- (4.388,5.706) -- (4.300,5.710) -- (4.212,5.706) -- (4.124,5.695) -- (4.037,5.676) -- (3.950,5.651) -- (3.864,5.619) -- (3.780,5.580) -- (3.697,5.535) -- (3.615,5.485) -- (3.536,5.429) -- (3.459,5.369) -- (3.384,5.305) -- (3.313,5.237) -- (3.245,5.166) -- (3.181,5.091) -- (3.121,5.014) -- (3.065,4.935) -- (3.015,4.853) -- (2.970,4.770) -- (2.931,4.686) -- (2.899,4.600) -- (2.874,4.513) -- (2.855,4.426) -- (2.844,4.338) -- (2.840,4.250) -- (2.844,4.162) -- (2.855,4.074) -- (2.874,3.987) -- (2.899,3.900) -- (2.931,3.814) -- (2.970,3.730) -- (3.015,3.647) -- (3.065,3.565) -- (3.121,3.486) -- (3.181,3.409) -- (3.245,3.334) -- (3.313,3.263) -- (3.384,3.195) -- (3.459,3.131) -- (3.536,3.071) -- (3.615,3.015) -- (3.697,2.965) -- (3.780,2.920) -- (3.864,2.881) -- (3.950,2.849) -- (4.037,2.824) -- (4.124,2.805) -- (4.212,2.794) -- (4.300,2.790) -- (4.388,2.794) -- (4.476,2.805) -- (4.563,2.824) -- (4.650,2.849) -- (4.736,2.881) -- (4.820,2.920) -- (4.903,2.965) -- (4.985,3.015) -- (5.064,3.071) -- (5.141,3.131) -- (5.216,3.195) -- (5.287,3.263) -- (5.355,3.334) -- (5.419,3.409) -- (5.479,3.486) -- (5.535,3.565) -- (5.585,3.647) -- (5.630,3.730) -- (5.669,3.814) -- (5.701,3.900) -- (5.726,3.987) -- (5.745,4.074) -- (5.756,4.162) -- cycle;

  \draw[moatblue,line width=1.35pt]
    (5.950,4.250) -- (5.946,4.347) -- (5.932,4.444) -- (5.910,4.541) -- (5.880,4.637) -- (5.841,4.732) -- (5.796,4.826) -- (5.743,4.918) -- (5.685,5.009) -- (5.620,5.098) -- (5.551,5.185) -- (5.478,5.269) -- (5.400,5.350) -- (5.319,5.428) -- (5.235,5.501) -- (5.148,5.570) -- (5.059,5.635) -- (4.968,5.693) -- (4.876,5.746) -- (4.782,5.791) -- (4.687,5.830) -- (4.591,5.860) -- (4.494,5.882) -- (4.397,5.896) -- (4.300,5.900) -- (4.203,5.896) -- (4.106,5.882) -- (4.009,5.860) -- (3.913,5.830) -- (3.818,5.791) -- (3.724,5.746) -- (3.632,5.693) -- (3.541,5.635) -- (3.452,5.570) -- (3.365,5.501) -- (3.281,5.428) -- (3.200,5.350) -- (3.122,5.269) -- (3.049,5.185) -- (2.980,5.098) -- (2.915,5.009) -- (2.857,4.918) -- (2.804,4.826) -- (2.759,4.732) -- (2.720,4.637) -- (2.690,4.541) -- (2.668,4.444) -- (2.654,4.347) -- (2.650,4.250) -- (2.654,4.153) -- (2.668,4.056) -- (2.690,3.959) -- (2.720,3.863) -- (2.759,3.768) -- (2.804,3.674) -- (2.857,3.582) -- (2.915,3.491) -- (2.980,3.402) -- (3.049,3.315) -- (3.122,3.231) -- (3.200,3.150) -- (3.281,3.072) -- (3.365,2.999) -- (3.452,2.930) -- (3.541,2.865) -- (3.632,2.807) -- (3.724,2.754) -- (3.818,2.709) -- (3.913,2.670) -- (4.009,2.640) -- (4.106,2.618) -- (4.203,2.604) -- (4.300,2.600) -- (4.397,2.604) -- (4.494,2.618) -- (4.591,2.640) -- (4.687,2.670) -- (4.782,2.709) -- (4.876,2.754) -- (4.968,2.807) -- (5.059,2.865) -- (5.148,2.930) -- (5.235,2.999) -- (5.319,3.072) -- (5.400,3.150) -- (5.478,3.231) -- (5.551,3.315) -- (5.620,3.402) -- (5.685,3.491) -- (5.743,3.582) -- (5.796,3.674) -- (5.841,3.768) -- (5.880,3.863) -- (5.910,3.959) -- (5.932,4.056) -- (5.946,4.153) -- cycle;

  \draw[moatverm,line width=1.8pt]
    (5.950,4.250) -- (5.946,4.347) -- (5.932,4.444) -- (5.910,4.541) -- (5.880,4.637) -- (5.841,4.732) -- (5.796,4.826) -- (5.743,4.918) -- (5.685,5.009) -- (5.620,5.098) -- (5.551,5.185) -- (5.478,5.269) -- (5.400,5.350);

  \fill[moatverm] (5.950,4.250) circle (2.3pt);
  \draw[moatverm,fill=white,line width=0.9pt] (2.650,4.250) circle (2.2pt);
  \draw[moatblue,fill=white,line width=0.8pt] (5.400,5.350) circle (1.9pt);
  \draw[moatblue,fill=white,line width=0.8pt] (4.300,5.900) circle (1.7pt);

  \fill[moatblue] (3.026,5.157) circle (1.8pt);
  \draw[moatblue,->,line width=0.85pt] (3.026,5.157) -- (2.52,5.57);
  \node[anchor=south east,font=\scriptsize,text=moatblue] at (2.66,5.58) {\(-\nabla g(q)\)};

  \node[anchor=north,font=\scriptsize,text=moatverm] at (6.76,4.16) {\(Q=(\pi/2,0)\)};
  \node[anchor=east,font=\scriptsize,text=moatverm] at (2.40,4.25) {\(-Q\)};
  \node[anchor=south west,font=\scriptsize,text=moatblue] at (5.46,5.40) {\((\pi/3,\pi/3)\)};
  \node[anchor=south,font=\scriptsize,text=subgray] at (4.30,6.12) {Shell \(\abs{g(k)} \le w\)};
  \node[anchor=center,font=\scriptsize\bfseries,text=moatblue] at (4.30,3.62) {\(\Moat:\ g(q)=0\)};
  \node[anchor=center,font=\scriptsize,text=subgray] at (4.30,3.26) {\(g(0) = 1\)};

  \draw[moatblue,line width=1.35pt] (1.28,1.76) -- (1.74,1.76);
  \node[anchor=west,font=\scriptsize] at (1.82,1.76) {Moat contour \(\Moat\)};
  \draw[moatverm,line width=1.8pt] (1.28,1.40) -- (1.74,1.40);
  \node[anchor=west,font=\scriptsize] at (1.82,1.40) {Fundamental arc (\(z\in[0,1]\))};

  \node[anchor=north west,font=\footnotesize\bfseries] at (1.14,7.46) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (1.00,0.95) rectangle (7.60,7.55);

\foreach \x/\xl in {-1/{-\pi}, -0.5/{-\pi/2}, 0/0, 0.5/{\pi/2}, 1/{\pi}} {
  \pgfmathsetmacro{\xx}{4.30+3.30*\x}
  \draw[black,line width=0.6pt] (\xx,0.95) -- (\xx,1.08);
  \draw[black,line width=0.6pt] (\xx,7.55) -- (\xx,7.42);
  \node[below=2pt,font=\scriptsize] at (\xx,0.95) {\(\xl\)};
}
\foreach \x in {-0.75,-0.25,0.25,0.75} {
  \pgfmathsetmacro{\xx}{4.30+3.30*\x}
  \draw[black,line width=0.45pt] (\xx,0.95) -- (\xx,1.02);
  \draw[black,line width=0.45pt] (\xx,7.55) -- (\xx,7.48);
}
\node[font=\footnotesize] at (4.30,0.28) {Crystal momentum \(q_1\)};

\foreach \y/\yl in {-1/{-\pi}, -0.5/{-\pi/2}, 0/0, 0.5/{\pi/2}, 1/{\pi}} {
  \pgfmathsetmacro{\yy}{4.25+3.30*\y}
  \draw[black,line width=0.6pt] (1.00,\yy) -- (1.13,\yy);
  \draw[black,line width=0.6pt] (7.60,\yy) -- (7.47,\yy);
  \node[left=2pt,font=\scriptsize] at (1.00,\yy) {\(\yl\)};
}
\foreach \y in {-0.75,-0.25,0.25,0.75} {
  \pgfmathsetmacro{\yy}{4.25+3.30*\y}
  \draw[black,line width=0.45pt] (1.00,\yy) -- (1.07,\yy);
  \draw[black,line width=0.45pt] (7.60,\yy) -- (7.53,\yy);
}
\node[rotate=90,font=\footnotesize] at (0.04,4.25) {Crystal momentum \(q_2\)};

\node[anchor=north west,font=\footnotesize\bfseries] at (8.18,7.50) {(b)};

\begin{scope}[shift={(9.05,4.95)}]
  \foreach \gx in {0.4,1.5,2.6} {
    \draw[midgray!35,line width=0.5pt] (\gx,0.15) -- (\gx,2.25);
  }
  \foreach \gy in {0.2,1.2,2.2} {
    \draw[midgray!35,line width=0.5pt] (0.35,\gy) -- (2.65,\gy);
  }
  \draw[moatblue,line width=1.35pt] (0.4,1.2) -- (2.6,1.2);
  \draw[moatblue,line width=1.35pt] (1.5,0.2) -- (1.5,2.2);

  \fill[moatblue] (1.5,1.2) circle (3.2pt);
  \foreach \px/\py in {0.4/1.2, 2.6/1.2, 1.5/0.2, 1.5/2.2} {
    \draw[moatblue,fill=white,line width=1.0pt] (\px,\py) circle (2.8pt);
  }
  \node[anchor=south west,font=\scriptsize,text=moatblue] at (1.58,1.26) {\(-1\)};
  \node[anchor=west,font=\scriptsize,text=moatblue] at (2.70,1.20) {\(+\tfrac{1}{2}\)};
  \node[anchor=south,font=\scriptsize,text=moatblue] at (1.50,2.30) {\(+\tfrac{1}{2}\)};
  \node[anchor=east,font=\scriptsize,text=moatblue] at (0.30,1.20) {\(+\tfrac{1}{2}\)};
  \node[anchor=north,font=\scriptsize,text=moatblue] at (1.50,0.12) {\(+\tfrac{1}{2}\)};

  \node[anchor=west,font=\scriptsize,align=left,text=black] at (3.45,1.62)
    {\textbf{Kinetic stencil}\\[1pt]\(\gamma\sum_x \norm{g(a)_x\psi}^2\)};
  \node[anchor=west,font=\scriptsize,align=left,text=moatverm] at (3.45,0.62)
    {\textbf{On-site repulsion}\\[1pt]\(\tfrac{\gamma u_{\mathrm{str}}}{2}\sum_x n_x(n_x-1)\)};
\end{scope}

\draw[midgray!35,line width=0.45pt] (8.35,4.48) -- (15.55,4.48);

\begin{scope}[shift={(8.32,1.35)}]
  \draw[moatblue,line width=1.2pt]
    (3.531,1.550) -- (3.519,1.683) -- (3.483,1.815) -- (3.425,1.945) -- (3.349,2.070) -- (3.258,2.191) -- (3.154,2.304) -- (3.041,2.408) -- (2.920,2.499) -- (2.795,2.575) -- (2.665,2.633) -- (2.533,2.669) -- (2.400,2.681) -- (2.267,2.669) -- (2.135,2.633) -- (2.005,2.575) -- (1.880,2.499) -- (1.759,2.408) -- (1.646,2.304) -- (1.542,2.191) -- (1.451,2.070) -- (1.375,1.945) -- (1.317,1.815) -- (1.281,1.683) -- (1.269,1.550) -- (1.281,1.417) -- (1.317,1.285) -- (1.375,1.155) -- (1.451,1.030) -- (1.542,0.909) -- (1.646,0.796) -- (1.759,0.692) -- (1.880,0.601) -- (2.005,0.525) -- (2.135,0.467) -- (2.267,0.431) -- (2.400,0.419) -- (2.533,0.431) -- (2.665,0.467) -- (2.795,0.525) -- (2.920,0.601) -- (3.041,0.692) -- (3.154,0.796) -- (3.258,0.909) -- (3.349,1.030) -- (3.425,1.155) -- (3.483,1.285) -- (3.519,1.417) -- cycle;

  \draw[moatplum,densely dashed,line width=1.15pt]
    (1.646,0.796) -- (1.658,0.663) -- (1.694,0.531) -- (1.752,0.401) -- (1.828,0.276) -- (1.919,0.155) -- (2.023,0.042) -- (2.136,-0.062) -- (2.257,-0.153) -- (2.382,-0.229) -- (2.512,-0.287) -- (2.644,-0.323) -- (2.777,-0.335) -- (2.910,-0.323) -- (3.042,-0.287) -- (3.172,-0.229) -- (3.297,-0.153) -- (3.418,-0.062) -- (3.531,0.042) -- (3.635,0.155) -- (3.726,0.276) -- (3.802,0.401) -- (3.860,0.531) -- (3.896,0.663) -- (3.908,0.796) -- (3.896,0.929) -- (3.860,1.061) -- (3.802,1.191) -- (3.726,1.316) -- (3.635,1.437) -- (3.531,1.550) -- (3.418,1.654) -- (3.297,1.745) -- (3.172,1.821) -- (3.042,1.879) -- (2.910,1.915) -- (2.777,1.927) -- (2.644,1.915) -- (2.512,1.879) -- (2.382,1.821) -- (2.257,1.745) -- (2.136,1.654) -- (2.023,1.550) -- (1.919,1.437) -- (1.828,1.316) -- (1.752,1.191) -- (1.694,1.061) -- (1.658,0.929) -- cycle;

  \fill[moatverm] (3.531,1.550) circle (2.3pt);
  \fill[moatverm] (1.646,0.796) circle (2.3pt);

  \node[anchor=north west,font=\scriptsize,text=moatverm] at (3.68,1.48) {\(k = Q\)};
  \node[anchor=east,font=\scriptsize,text=moatverm] at (1.50,0.74) {\(k = -q\)};

  \node[anchor=west,font=\scriptsize,text=moatblue] at (2.82,2.60) {\(g(k) = 0\)};
  \node[anchor=west,font=\scriptsize,text=moatplum] at (3.84,0.22) {\(g(Q-q-k) = 0\)};

  \node[anchor=west,font=\scriptsize,align=left,text=subgray] at (4.25,2.22)
    {\textbf{Two-body crossing}\\[1pt]
     \(J(q) = \abs{\sin q_2}\)\\[1pt]
     \(c(q) = 4\pi J(q)\)};
\end{scope}
\end{tikzpicture}
\caption{Momentum-space moat geometry, lattice Hamiltonian, and two-body scattering kinematics of the square-lattice model~\eqref{eq:intro-H}.
\textbf{(a)} Principal Brillouin zone \([-\pi,\pi]^2\) showing the exact zero-energy moat contour \(\Moat = \{q : \cos q_1 + \cos q_2 = 1\}\) (solid blue), its thin normal shell \(\abs{g(k)} \le w\) (pale blue), the eight symmetry arcs bounded by the coordinate axes and diagonals (dotted lines), the fundamental horizontal-axis arc parametrized by \(z \in [0,1]\) (thick vermilion), the reference momentum \(Q = (\pi/2, 0)\) (filled vermilion circle), and the opposite axial point \(-Q\) (open circle) where the crossing Jacobian \(J(q) = \abs{\sin q_2}\) vanishes. All regions outside the normal shell are left white.
\textbf{(b)} Top: the real-space five-point kinetic stencil \(g(a)_x\) (filled central site with coefficient \(-1\), open nearest neighbors with coefficient \(+1/2\)) paired with the on-site repulsion \((\gamma u_{\mathrm{str}}/2)n_x(n_x - 1)\). Bottom: transverse intersection of the moat \(g(k) = 0\) (solid blue) with its shifted reflection \(g(Q - q - k) = 0\) (dashed plum, drawn for \(q = (\pi/3, \pi/3)\)) at the two zero-energy points \(k = Q\) and \(k = -q\), whose crossing Jacobian \(J(q) = \abs{\det(\nabla g(Q), \nabla g(q))} = \abs{\sin q_2}\) controls both the logarithmic divergence \(\frac{1}{\pi J(q)}\log(1/a)\) of the two-body Green function and the squared half-width parameter \(c(q) = 4\pi J(q)\) (half-width at half maximum \(\sqrt{c(q)}\)) of the normal Lorentzian profile \(Z_q(t)\).}
\label{fig:moat-geometry}
\end{figure}

\subsection{Main results}\label{subsec:main-results}

For a finite periodic square \(\Lambda_L = (\Z/L\Z)^2\) (\(L \ge 1\)) and integer particle number \(N \ge 0\) (with \(N \le L^2\) when \(u = \infty\)), let \(\mathcal{S}_u(L, N)\) denote the set of normalized \(N\)-particle states \(\psi\) obeying the hard-core constraint \(n_x \le 1\) when \(u = \infty\) and unrestricted site occupations when \(u \in (0,\infty)\). Let \(E_u(L, N)\) denote the canonical ground-state energy in dimensionless units of \(\gamma\), defined as the infimum of the quadratic form \(\mathcal{E}_u(\psi) = \sum_{x\in\Lambda_L}\norm{g(a)_x\psi}^2 + \frac{u_{\mathrm{str}}}{2}\sum_{x\in\Lambda_L}\norm{a_x^2\psi}^2\) over \(\psi \in \mathcal{S}_u(L, N)\). We write \(n_L := N/L^2\) for the finite-box density and set \(\ell(n) := \log(1/n)\) for \(0 < n < 1\).

Our first main theorem establishes the finite-volume variational principle, the unique canonical thermodynamic limit at every density \(n \in (0, 1)\), and global non-asymptotic bounds valid across the full density interval.

\begin{theorem}[Canonical thermodynamic limit and global bounds]\label{thm:main-thermo}
Fix \(\gamma > 0\) and an interaction parameter \(u \in (0, \infty]\), with \(u_{\mathrm{str}} = u\) for \(u < \infty\) and \(u_{\mathrm{str}} = 0\), \(1/u = 0\) for hard-core bosons (\(u = \infty\)).
\begin{enumerate}
  \item \emph{Finite-volume variational attainment.} For every \(L \ge 1\) and \(N \ge 0\) (with \(N \le L^2\) when \(u = \infty\)), the ground energy \(E_u(L, N)\) is attained by a state \(\psi \in \mathcal{S}_u(L, N)\), and every \(\psi \in \mathcal{S}_u(L, N)\) satisfies \(\sum_k \norm{a_k\psi}^2 = N\) and
  \[
    \gamma\,\mathcal{E}_u(\psi)
    = \sum_{k \in \Lambda_L} \varepsilon_\gamma(q_k)\norm{a_k\psi}^2
      + \frac{\gamma\, u_{\mathrm{str}}}{2} \sum_{x \in \Lambda_L} \langle \psi, n_x(n_x - 1)\psi\rangle,
  \]
  where \(q_k = (2\pi k_1/L, 2\pi k_2/L)\) and the interaction term vanishes identically in the hard-core sector (Proposition~\ref{prop:finite-model}).
  \item \emph{Unique canonical thermodynamic limit.} For every \(n \in (0, 1)\), there exists a unique real number \(e_u(n)\) such that for all sequences \(L_j \to \infty\) and \(N_j \ge 0\) with \(N_j / L_j^2 \to n\),
  \[
    \lim_{j \to \infty} \frac{\gamma\,E_u(L_j, N_j)}{L_j^2} = e_u(n)
  \]
  (Theorem~\ref{thm:thermo}).
  \item \emph{Global non-asymptotic bounds.} For every \(n \in (0, 1)\),
  \begin{equation}\label{eq:main-global-bounds}
    \frac{\gamma\, n^3}{823296 + 8/u} \le e_u(n) \le 10^{29}\,\gamma\, n^{5/2},
  \end{equation}
  so in particular \(e_u(n) > 0\); the cubic lower bound holds already on every finite box with \(0 < n_L \le 1\) and \(n_L L \ge 32\) for every admissible state \(\psi \in \mathcal{S}_u(L, N)\) (Theorem~\ref{thm:global-bounds}). Moreover, for all \(n \in (0, 1)\) with \(\ell(n) \ge 3000\), \(e_u(n) \le 2.56 \times 10^{11}\,\gamma\,n^{5/2}/\sqrt{\ell(n)}\) uniformly in \(u \in (0,\infty]\), while for all \(n \in (0, 1/2)\), \(e_u(n) \le e_\infty(n) \le (1 + 54/u)\,e_u(n)\) (Theorem~\ref{thm:coarse-dilute}).
\end{enumerate}
\end{theorem}

To state the exact three-term dilute expansion, let \(\dd\omega = \dd s / ((2\pi)^2 \abs{\nabla g(q)})\) be the coarea measure along the moat \(\Moat\), let \(J(q) = \abs{\sin q_2}\) be the crossing Jacobian relative to \(Q = (\pi/2, 0)\), and set \(c(q) = 4\pi J(q)\) and \(Z_q(t) = c(q)/(t^2 + c(q))\) for \(J(q) > 0\). As proved in Section~\ref{sec:integrals}, both \(c(q)^{-1/2}\) and \(c(q)^{1/2}\) are integrable with respect to \(\dd\omega\), defining two strictly positive geometric constants
\begin{equation}\label{eq:intro-I-CD}
  \Iconst := \pi \int_{\Moat} c(q)^{-1/2}\,\dd\omega(q) > 0,
  \qquad
  C_D := \frac{\pi}{2\Iconst^2} \int_{\Moat} c(q)^{1/2}\,\dd\omega(q) > 0,
\end{equation}
and the renormalized two-body finite part \(R(q)\) together with the response minimizer \(d^*(D) \in [-2, 0]\) define the finite, \(u\)-independent constant \(\Bconst = \Bconst_1 + \Bconst_2 \in \R\) given explicitly in~\eqref{eq:def-B1}--\eqref{eq:def-B2}.

\begin{theorem}[Exact three-term dilute energy expansion]\label{thm:main-expansion}
All integral convergence conditions defining \(\Iconst > 0\), \(C_D > 0\), \(R(q)\) (for \(q \in \Moat\) with \(J(q) > 0\)), \(d^*(D)\), and \(\Bconst = \Bconst_1 + \Bconst_2\) hold unconditionally (Theorems~\ref{thm:contour-constants}--\ref{thm:variational-B}). For every fixed interaction parameter \(u \in (0, \infty]\), define
\begin{equation}\label{eq:intro-Bstar}
  B_u^* := \frac{2\Bconst}{\Iconst} + \frac{\Iconst C_D}{u},
  \qquad
  c_u := -\frac{\Bconst}{\Iconst^2} - \frac{C_D}{2u} = -\frac{B_u^*}{2\Iconst},
\end{equation}
and, for sufficiently small \(n > 0\) with \(\ell(n) > 1\), set \(T(n) := \ell(n) + \log\ell(n) > 0\), \(E_0(n) := n^{5/2}/\sqrt{T(n)}\), and \(E_1(n) := E_0(n)/T(n)\). Then:
\begin{enumerate}
  \item \emph{Inverse-square-root expansion.} There exists a remainder function \(r_u : (0,\infty) \to \R\) independent of \(\gamma\), satisfying \(\lim_{n \downarrow 0} r_u(n) = 0\), such that for all sufficiently small \(n > 0\),
  \begin{equation}\label{eq:main-sqrt}
    \ell(n) + \log\ell(n) + B_u^* + r_u(n) > 0
  \end{equation}
  and, simultaneously for every \(\gamma > 0\),
  \begin{equation}\label{eq:main-energy}
    e_u(n) = \frac{\gamma\, n^{5/2}}{\Iconst\sqrt{\ell(n) + \log\ell(n) + B_u^* + r_u(n)}}.
  \end{equation}
  Equivalently, the normalized residual \(\Res_{\gamma,u}(n) := \bigl(\gamma n^{5/2}/(\Iconst e_u(n))\bigr)^2 - \ell(n) - \log\ell(n)\) satisfies \(\lim_{n\downarrow 0} \Res_{\gamma,u}(n) = B_u^*\) for every \(\gamma > 0\) (Theorem~\ref{thm:finite-full}).
  \item \emph{Additive expansion.} For every \(\gamma > 0\),
  \begin{equation}\label{eq:main-additive}
    \lim_{n \downarrow 0} \frac{e_u(n)/\gamma - E_0(n)/\Iconst}{E_1(n)} = c_u = -\frac{\Bconst}{\Iconst^2} - \frac{C_D}{2u},
  \end{equation}
  which expands to second logarithmic order as
  \[
    \lim_{n \downarrow 0} \frac{\ell(n)}{\log\ell(n)}\!\left(\frac{\Iconst\, e_u(n)}{\gamma\, n^{5/2}/\sqrt{\ell(n)}} - 1\right) = -\frac{1}{2}.
  \]
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:main-expansion} isolates the exact coupling dependence of the dilute energy and yields a lattice contact law analogous to Tan's adiabatic sweep relation~\cite{Tan2008a,Tan2008b} and its bosonic extension~\cite{WernerCastin2012}; rather than differentiating the thermodynamic energy via the Hellmann--Feynman theorem~\cite{Hellmann1937,Feynman1939}, we establish the pair-density limit directly through finite-volume variational secants.

\begin{theorem}[Coupling contrasts and universal on-site pair density]\label{thm:main-contact}
Let \(s(n) := n^{5/2}/\ell(n)^{3/2}\).
\begin{enumerate}
  \item \emph{Coupling contrast.} For every \(\gamma > 0\) and every pair of fixed couplings \(u, v \in (0, \infty]\),
  \begin{equation}\label{eq:main-contrast}
    \lim_{n \downarrow 0} \frac{e_v(n) - e_u(n)}{\gamma\, s(n)} = \frac{C_D}{2}\left(\frac{1}{u} - \frac{1}{v}\right).
  \end{equation}
  In particular, \(e_\infty(n) - e_u(n) \sim (\gamma C_D/(2u))\,n^{5/2}\ell(n)^{-3/2}\) for every finite \(u > 0\), and \(B_u^* - B_\infty^* = \Iconst C_D / u > 0\).
  \item \emph{Universal finite-volume pair density.} Fix any finite repulsion \(u \in (0, \infty)\). For every family of finite-volume ground states \(\psi_{n,L,N} \in \mathcal{S}_u(L, N)\) attaining \(E_u(L, N)\) (with arbitrary selection across degenerate ground spaces and no assumption that \(e_u(n)\) is differentiable in \(u\) or that a fixed-density thermodynamic limit exists for pairs), the per-site ordered-pair density
  \[
    \rho_{\mathrm{pair}}(\psi) := \frac{1}{L^2} \sum_{x \in \Lambda_L} \langle \psi, n_x(n_x - 1)\psi\rangle
    = \frac{1}{L^2} \sum_{x \in \Lambda_L} \norm{a_x^2 \psi}^2
  \]
  satisfies the sequential thermodynamic-then-dilute bound
  \begin{equation}\label{eq:main-contact}
    \lim_{n \downarrow 0} \limsup_{\substack{L \to \infty \\ N/L^2 \to n}}
    \left\lvert \frac{\rho_{\mathrm{pair}}(\psi_{n,L,N})}{n^{5/2}/\ell(n)^{3/2}} - \frac{C_D}{u^2} \right\rvert = 0.
  \end{equation}
  Equivalently, for every \(\varepsilon > 0\) there exists \(n_0(\varepsilon, u) > 0\) such that for every \(n \in (0, n_0)\) there exist \(L_0(n, \varepsilon, u)\) and \(\delta(n, \varepsilon, u) > 0\) with \(\abs{\rho_{\mathrm{pair}}(\psi_{n,L,N})/s(n) - C_D/u^2} < \varepsilon\) whenever \(L \ge L_0\) and \(\abs{N/L^2 - n} < \delta\) (Theorem~\ref{thm:contact}).
\end{enumerate}
\end{theorem}

\subsection{Proof overview}\label{subsec:overview}

Write \(A_{\gamma,u}(n) := \bigl(e_u(n)/\gamma - E_0(n)/\Iconst\bigr)/E_1(n)\) for the normalized additive coefficient appearing in~\eqref{eq:main-additive}. The argument proceeds in five stages that match \(c_u\) from both above and below:
\begin{itemize}
  \item \emph{Canonical thermodynamics and non-asymptotic bounds (Section~\ref{sec:model}).} Opening a periodic torus along a translated cut achieving at least the average retained interior kinetic saving controls the boundary energy by \(100 N/L\), allowing disjoint tiles to be packed into arbitrary larger boxes and yielding the unique canonical thermodynamic limit for all \(n \in (0, 1)\). A four-fold dyadic shell telescoping bound for local two-annihilation operators establishes the all-state cubic lower bound~\eqref{eq:main-global-bounds}, while hard-core exponential cluster trial states converted into canonical sectors yield the uniform \(n^{5/2}\) and \(n^{5/2}/\sqrt{\ell}\) upper bounds.
  \item \emph{Moat contour analysis and dual variational constant (Section~\ref{sec:integrals}).} Covering \(\Moat\) (outside the eight axial and diagonal endpoints) by eight open symmetry arcs with the quartic cosine coordinate \(\min(\cos q_1, \cos q_2) = z^4/2\) cancels the axial \(J(q)^{-1/2}\) singularity pointwise and yields \(\Iconst, C_D > 0\). Sublevel-set area estimates for \(h_2(Q-q, k)\) prove the existence and logarithmic growth bound of the two-body finite part \(R(q)\), while completion of the square in the displacement profile \(d(D)\) (after integrating over \(q\) and \(t\)) and pointwise in an exchange-symmetric four-leg transfer field \(\beta(D,q,t)\) characterizes \(\Bconst = \Bconst_1 + \Bconst_2\) as a simultaneous infimum over smooth compactly supported pairs \((d, \beta)\).
  \item \emph{Sharp multi-body upper bound (Section~\ref{sec:upper}).} Solving the lattice massive two- and three-body problem with a smooth approximation \(d \approx d^*\) and assembling a symmetric four-body correlation tensor produces canonical trial states achieving \(A_{\gamma,u}(n) \le c_u + \varepsilon\) for every fixed finite \(u > 0\); tagged multi-occupancy compression at a large auxiliary coupling \(v = 2(9 + c)\) with a particle-number reserve removes the residual interaction overhead as \(c \to \infty\) and extends the sharp upper bound to \(u = \infty\).
  \item \emph{Sharp hard-core lower bound (Section~\ref{sec:lower-hard}).} Localizing low-energy canonical states first establishes the universal iterated-logarithm behavior and bounded residual \(\abs{\Res_{\gamma,u}(n)} \le C_2(u)\), and proves that almost all particle occupation concentrates inside four tiny axial neighborhoods around \((\pm\pi/2, 0)\) and \((0, \pm\pi/2)\). Coupling the resulting canonical trimer and quartet channels to a smooth admissible pair \((d, \beta)\) matches the upper bound at order \(E_1(n)\) for hard-core bosons, pinning down \(A_{\gamma,\infty}(n) \to -\Bconst/\Iconst^2\).
  \item \emph{Finite repulsion and universal pair density (Section~\ref{sec:lower-finite}).} Splitting any untruncated \(N\)-particle state by its multiply-occupied-site tag \(j(x) = m(x)\mathbf{1}_{\{m(x)\ge 2\}}\) extracts an \(M\)-particle hard-core state \(\phi\), a defect set \(\abs{S} \le N - M\), a contact field \(D_x\) whose components outside \(S\) are hard-core and occupied at \(x\), and a particle-loss penalty \(\mu(N - M)\) with \(b + \mu \le u/2\). Completing the square against the contact response and sending \(b = u/2 - \xi \uparrow u/2\), \(\mu = \xi \downarrow 0\) recovers the exact shift \(-C_D/(2u)\). Variational secant bounds in \(u\) then upgrade the coupling contrasts~\eqref{eq:main-contrast} to the unconditional finite-volume contact law~\eqref{eq:main-contact}.
\end{itemize}

\subsection{Scope and formal verification}\label{subsec:scope}

Several boundaries of our theorems are essential to keep in view. First, the limit order in Theorems~\ref{thm:main-expansion} and~\ref{thm:main-contact} is strictly sequential: the thermodynamic limit \(L \to \infty\), \(N/L^2 \to n\) is taken first at each fixed density \(n \in (0, 1)\), and the dilute limit \(n \downarrow 0\) is taken afterward, without requiring existence of a separate fixed-density thermodynamic limit for the pair density. Second, the density threshold in Theorem~\ref{thm:main-expansion} is allowed to depend on the fixed interaction strength \(u\); uniformity across the joint weak-coupling limit \(n \downarrow 0\), \(u \downarrow 0\) is not claimed. Third, our theorems concern the canonical ground-state energy density and the on-site pair density; they do not prove differentiability of \(e_u(n)\) with respect to \(n\) or \(u\), nor do they establish or exclude Bose--Einstein condensation, fragmented condensation, composite-fermion order, or a Bose-metal phase.

The formal statements corresponding to our main theorems and finite-volume bounds have been mechanically verified in the public companion repository \url{https://github.com/takkyu2/moat-energy-lean} (archived at Zenodo, DOI~\url{https://doi.org/10.5281/zenodo.25667866}) using Lean~4.36.0~\cite{Lean4} and Mathlib~\cite{Mathlib}, with both Lean's default kernel and independent external checkers accepting the proof closure under Lean's three standard axioms. To keep the mathematical exposition self-contained, the standalone repository architecture, exact declaration concordances, module mappings, and verification scope are collected in Appendix~\ref{app:verification}.

\section{Lattice Model and Canonical Thermodynamic Limit}\label{sec:model}

In this section we define the untruncated bosonic lattice Hamiltonian on finite periodic squares, establish the canonical thermodynamic limit for all densities \(n \in (0, 1)\), and prove the global non-asymptotic bounds and strong-repulsion comparisons that underpin the sharp dilute analysis.

\subsection{Untruncated bosonic Fock space and finite-volume energy}\label{subsec:finite-model}

For an integer side length \(L \ge 1\), let \(\Lambda_L := (\Z/L\Z)^2\) be the periodic square torus of volume \(V_L := L^2\), with unit coordinate steps \(e_1 = (1, 0)\) and \(e_2 = (0, 1)\). An occupation configuration on \(\Lambda_L\) is a map \(m : \Lambda_L \to \Nat\) with no fixed upper bound on \(m(x)\) and total particle number \(\abs{m} := \sum_{x\in\Lambda_L} m(x)\). The bosonic Fock space \(\Fock(\Lambda_L)\) consists of finitely supported complex amplitudes \(\psi : \Nat^{\Lambda_L} \to \C\) endowed with the standard \(\ell^2\) inner product
\[
  \ip{\phi}{\psi} := \sum_{m \in \operatorname{supp}\psi} \overline{\phi(m)}\,\psi(m),
  \qquad
  \norm{\psi}^2 = \sum_{m \in \operatorname{supp}\psi} \abs{\psi(m)}^2.
\]
The canonical annihilation and creation operators \(a_x, a_x^\dagger\) act on occupation basis kets \(\ket{m}\) by
\[
  (a_x\psi)(m) = \sqrt{m(x) + 1}\,\psi(m + \delta_x),
  \qquad
  a_x^\dagger\ket{m} = \sqrt{m(x) + 1}\,\ket{m + \delta_x},
\]
where \(\delta_x(y) = 1\) if \(y = x\) and \(0\) otherwise. They obey the exact canonical commutation relations \([a_x, a_y] = 0\) and \([a_x, a_y^\dagger] = \delta_{xy}\), together with the occupation and ordered-pair identities
\begin{equation}\label{eq:fock-identities}
  \norm{a_x\psi}^2 = \sum_{m \in \operatorname{supp}\psi} m(x)\,\abs{\psi(m)}^2,
  \qquad
  \norm{a_x^2\psi}^2 = \sum_{m \in \operatorname{supp}\psi} m(x)\bigl(m(x) - 1\bigr)\,\abs{\psi(m)}^2.
\end{equation}

We parametrize the on-site repulsion by \(u \in (0, \infty]\), writing \(u\) for a finite strictly positive coupling and \(u = \infty\) for the hard-core constraint (with conventions \(u_{\mathrm{str}} = u\) for \(u < \infty\), \(u_{\mathrm{str}} = 0\) for \(u = \infty\), and \(u^{-1} = 0\) for \(u = \infty\)). A configuration \(m\) is \(u\)-allowed if \(m(x) \le 1\) for all \(x \in \Lambda_L\) whenever \(u = \infty\), and unrestricted whenever \(u \in (0, \infty)\). The canonical \(N\)-particle state space \(\mathcal{S}_u(L, N)\) consists of all unit vectors \(\psi \in \Fock(\Lambda_L)\) (\(\norm{\psi} = 1\)) supported exclusively on \(u\)-allowed configurations with \(\abs{m} = N\). Notice that \(\mathcal{S}_u(L, N)\) is the unit sphere of a finite-dimensional subspace of \(\Fock(\Lambda_L)\), nonempty for every \(N \ge 0\) when \(u < \infty\) (since all \(N\) particles may occupy a single site) and nonempty whenever \(N \le L^2\) when \(u = \infty\).

Using the five-point kinetic stencil \(g(a)_x\) in~\eqref{eq:intro-stencil}, we define the dimensionless kinetic energy, ordered-pair count, and total quadratic form by
\begin{equation}\label{eq:model-form}
  T_{\mathrm{kin}}(\psi) := \sum_{x \in \Lambda_L} \norm{g(a)_x\psi}^2,
  \qquad
  P(\psi) := \sum_{x \in \Lambda_L} \norm{a_x^2\psi}^2,
  \qquad
  \mathcal{E}_u(\psi) := T_{\mathrm{kin}}(\psi) + \frac{u_{\mathrm{str}}}{2}\,P(\psi).
\end{equation}
On hard-core states \(a_x^2\psi = 0\) at every site, so \(P(\psi) = 0\) and \(\mathcal{E}_\infty(\psi) = T_{\mathrm{kin}}(\psi)\). The finite-volume ground energy and per-site energy density in units of \(\gamma\) are
\begin{equation}\label{eq:model-ground}
  E_u(L, N) := \inf_{\psi \in \mathcal{S}_u(L, N)} \mathcal{E}_u(\psi),
  \qquad
  e_u(L, N) := \frac{E_u(L, N)}{L^2}.
\end{equation}
For each discrete momentum label \(k = (k_1, k_2) \in \Lambda_L\), define the crystal momentum \(q_k := (2\pi k_1/L, 2\pi k_2/L)\) and the normalized Fourier annihilator
\[
  a_k := \frac{1}{L} \sum_{x \in \Lambda_L} \exp\!\left(-\frac{2\pi\ii}{L}(k_1 x_1 + k_2 x_2)\right) a_x.
\]

\begin{proposition}[Finite-volume attainment and momentum-space form]\label{prop:finite-model}
For every \(L \ge 1\), \(N \ge 0\), \(\gamma > 0\), and \(u \in (0, \infty]\) (with \(N \le L^2\) if \(u = \infty\)):
\begin{enumerate}
  \item There exists a normalized ground state \(\psi \in \mathcal{S}_u(L, N)\) attaining \(E_u(L, N) = \mathcal{E}_u(\psi)\).
  \item Every \(\psi \in \mathcal{S}_u(L, N)\) satisfies \(E_u(L, N) \le \mathcal{E}_u(\psi)\), \(\sum_{k \in \Lambda_L} \norm{a_k\psi}^2 = N\), and
  \[
    \gamma\,\mathcal{E}_u(\psi)
    = \sum_{k \in \Lambda_L} \varepsilon_\gamma(q_k)\norm{a_k\psi}^2
      + \frac{\gamma\, u_{\mathrm{str}}}{2} \sum_{m \in \operatorname{supp}\psi}
        \left(\sum_{x \in \Lambda_L} m(x)\bigl(m(x) - 1\bigr)\right)\abs{\psi(m)}^2.
  \]
  \item For all \(N \le L^2\) and \(0 < u_1 \le u_2 < \infty\), \(0 \le E_{u_1}(L, N) \le E_{u_2}(L, N) \le E_\infty(L, N) \le 9N\).
\end{enumerate}
\end{proposition}

\begin{proof}
Because \(\mathcal{S}_u(L, N)\) is the unit sphere of a finite-dimensional complex vector space and \(\mathcal{E}_u\) is a finite sum of squared norms of linear operators, the set of energy values is compact and nonempty, ensuring attainment of the infimum. Discrete Fourier orthogonality yields Parseval's identity \(\sum_k \norm{a_k\psi}^2 = \sum_x \norm{a_x\psi}^2 = N\) and diagonalizes the stencil as \(\widehat{g(a)}_k = g(q_k)\,a_k\), where \(g(q_k) = \cos q_{k,1} + \cos q_{k,2} - 1\). Combined with~\eqref{eq:fock-identities}, this gives the displayed momentum-space representation. Monotonicity in \(u\) follows immediately from the variational principle and the inclusion \(\mathcal{S}_\infty(L, N) \subset \mathcal{S}_u(L, N)\). Finally, since \(-3 \le g(q) \le 1\) everywhere, \(g(q)^2 \le 9\), so every hard-core state satisfies \(T_{\mathrm{kin}}(\psi) \le 9N\), yielding \(E_\infty(L, N) \le 9N\).
\end{proof}

\subsection{Box-tiling construction and the canonical thermodynamic limit}\label{subsec:thermo}

While stability in the sense of Fisher and Ruelle~\cite{FisherRuelle1966} is immediate from the nonnegativity of \(\mathcal{E}_u\), proving canonical subadditivity for the periodic stencil~\eqref{eq:intro-stencil} requires cutting a box \(\Lambda_L\) open with a surface cost of order \(O(N/L)\) before embedding disjoint copies into a larger torus \(\Lambda_K\) (see Refs.~\cite{Griffiths1964,Ruelle1969} for lattice thermodynamic limits and boundary-condition control).

\begin{lemma}[Translated-cut embedding and disjoint box packing]\label{lem:box-packing}
Let \(L, K \ge 1\), \(N, M \ge 0\), and \(u \in (0, \infty]\).
\begin{enumerate}
  \item For any \(\psi \in \mathcal{S}_u(L, N)\) and any injective embedding \(\iota : \Lambda_L \hookrightarrow \Lambda_K\) whose interior set (sites whose four nearest-neighbor shifts are intertwined by \(\iota\)) has cardinality at least \(L^2 - 4L\), there exists a translation \(t \in \Lambda_L\) such that embedding the translated state into \(\iota(\Lambda_L)\) produces a state \(\phi \in \mathcal{S}_u(K, N)\) supported on \(\iota(\Lambda_L)\) with
  \[
    \mathcal{E}_u(\phi) \le \mathcal{E}_u(\psi) + \frac{100 N}{L}.
  \]
  \item Whenever \(N \le L^2\) and \(p \in \Nat\) satisfies \(p \le \lfloor K/L \rfloor^2\), \(p N \le M\), and \(M + p L^2 \le K^2 + p N\),
  \begin{equation}\label{eq:pack-ground}
    E_u(K, M) \le p\left(E_u(L, N) + \frac{100 N}{L}\right) + 9(M - p N).
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For each site \(x \in \Lambda_L\), define the nonnegative local saving
\[
  s_x(\psi) := 5\bigl(\norm{a_{x+e_1}\psi}^2 + \norm{a_{x-e_1}\psi}^2 + \norm{a_{x+e_2}\psi}^2 + \norm{a_{x-e_2}\psi}^2 + \norm{a_x\psi}^2\bigr) - \norm{g(a)_x\psi}^2 \ge 0,
\]
where nonnegativity follows from the Cauchy--Schwarz inequality applied to the five terms in \(g(a)_x\). Summing over \(\Lambda_L\) yields \(\sum_{x\in\Lambda_L} s_x(\psi) = 25 N - T_{\mathrm{kin}}(\psi)\). If \(I \subset \Lambda_L\) denotes the interior sites of \(\iota\) with \(\abs{I} \ge L^2 - 4L\), averaging \(\sum_{x\in I} s_{x+t}(\psi)\) over all translations \(t \in \Lambda_L\) produces a shift \(t\) achieving at least the average retained interior saving: \(\abs{I}\sum_x s_x(\psi) \le L^2 \sum_{x\in I} s_{x+t}(\psi)\). Embedding \(\psi\) shifted by \(t\) preserves both the interaction term \(P(\psi)\) and the interior savings \(s_{x+t}(\psi)\) while dropping nonnegative boundary savings outside \(I\); rearranging \(25 N - T_{\mathrm{kin}}(\phi) \ge (\abs{I}/L^2)(25 N - T_{\mathrm{kin}}(\psi))\) gives \(T_{\mathrm{kin}}(\phi) \le T_{\mathrm{kin}}(\psi) + 4L \cdot 25 N / L^2 = T_{\mathrm{kin}}(\psi) + 100 N/L\).

For part~(2), partition \(\Lambda_K\) to embed \(p\) disjoint \(L \times L\) tiles (each having interior cardinality at least \(\max(L-2, 0)^2 \ge L^2 - 4L\)), placing an independent ground state of \(E_u(L, N)\) on each tile. The complement of the \(p\) tiles contains \(K^2 - p L^2 \ge M - p N\) uncovered sites; populating \(M - p N\) of these sites with one particle each yields a hard-core product state on the complement of energy at most \(9(M - p N)\). Because the tensor factors have disjoint spatial supports and fixed particle numbers (so \(\ip{a_x\eta}{\eta} = 0\) on every factor, eliminating inter-tile cross terms in the stencil), both the kinetic form and the on-site pair count are additive across components, proving~\eqref{eq:pack-ground}.
\end{proof}

\begin{theorem}[Canonical thermodynamic limit]\label{thm:thermo}
For every \(u \in (0, \infty]\) and every density \(n \in (0, 1)\), there exists a unique thermodynamic limit \(e_u^{\mathrm{red}}(n) \in [0, 9n]\) such that for every pair of sequences \(L_j \to \infty\) and \(N_j \ge 0\) with \(N_j/L_j^2 \to n\),
\[
  \lim_{j\to\infty} e_u(L_j, N_j) = e_u^{\mathrm{red}}(n).
\]
Setting \(e_u(n) := \gamma\,e_u^{\mathrm{red}}(n)\) gives \(\lim_{j\to\infty} \gamma\,e_u(L_j, N_j) = e_u(n)\). Moreover, for all \(0 < n < 1\) and \(0 < u_1 \le u_2 < \infty\),
\[
  0 \le e_{u_1}(n) \le e_{u_2}(n) \le e_\infty(n) \le 9\gamma n,
\]
and vacuum dilution is sublinear: for all \(0 < n < m < 1\), \(e_u(n) \le (n/m)\,e_u(m)\).
\end{theorem}

\begin{proof}
For any sequence \(L_j \to \infty\) with \(N_j/L_j^2 \to n < 1\), eventually \(N_j \le L_j^2\) and hence \(e_u(L_j, N_j) \in [0, 9]\). Compactness yields at least one subsequential limit \(a\) along \(N_L = \lfloor n L^2 \rfloor\). Given any two subsequential limits \(a\) (at density \(n\)) and \(b\) (at density \(m < 1\)), fix \(\alpha \in (0, 1)\) with \(\alpha m < n\) and \(n + \alpha < 1 + \alpha m\), choose \(p_K = \lfloor (\alpha/L^2) K^2 \rfloor\), and pass first to the limit along the sequence realizing \(a\) and then along the sequence realizing \(b\) in~\eqref{eq:pack-ground}; the surface term \(100(N/L^2)/L\) vanishes, giving
\begin{equation}\label{eq:thermo-compare}
  a \le \alpha b + 9(n - \alpha m).
\end{equation}
Setting \(m = n\) and letting \(\alpha \uparrow 1\) yields \(a \le b\); by symmetry all subsequential limits at density \(n\) coincide, establishing both existence and sequence-independence of the limit \(e_u^{\mathrm{red}}(n)\). Monotonicity in \(u\) and the upper bound \(9n\) pass directly from Proposition~\ref{prop:finite-model}(3). Finally, taking \(m \in (n, 1)\) and letting \(\alpha \uparrow n/m\) in~\eqref{eq:thermo-compare} yields \(e_u^{\mathrm{red}}(n) \le (n/m)\,e_u^{\mathrm{red}}(m)\).
\end{proof}

\subsection{Non-asymptotic bounds and coarse dilute scaling}\label{subsec:global-bounds}

Before deriving the sharp three-term expansion, we record the non-asymptotic bounds that certify strict positivity \(e_u(n) > 0\) at all densities \(n \in (0, 1)\) and control both the \(n^{5/2}/\sqrt{\ell}\) upper scale and the strong-repulsion comparison.

\begin{theorem}[All-state cubic lower bound and global five-halves upper bound]\label{thm:global-bounds}
Let \(u \in (0, \infty]\) and \(\gamma > 0\).
\begin{enumerate}
  \item \emph{Finite-volume all-state cubic lower bound.} On every periodic square \(\Lambda_L\) (\(L \ge 1\)) and for every \(N \ge 1\) with \(0 < n_L = N/L^2 \le 1\) and \(n_L L \ge 32\), every admissible state \(\psi \in \mathcal{S}_u(L, N)\) obeys
  \begin{equation}\label{eq:all-state-cubic}
    n_L^3 L^2 \le \left(823296 + \frac{8}{u}\right) \mathcal{E}_u(\psi).
  \end{equation}
  Consequently, for every \(n \in (0, 1)\),
  \begin{equation}\label{eq:thermo-cubic}
    0 < \frac{\gamma\, n^3}{823296 + 8/u} \le e_u(n).
  \end{equation}
  \item \emph{Global five-halves upper bound.} For every \(n \in (0, 1)\),
  \begin{equation}\label{eq:global-five-halves}
    e_u(n) \le 10^{29}\,\gamma\, n^{5/2}.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch]
For~(1), given a momentum subset \(S \subset \Lambda_L\), let \(a_S(x) = L^{-1}\sum_{k\in S} \mathrm{e}^{2\pi\ii k\cdot x/L} a_k\) denote the momentum-filtered local annihilator, and let \(S_s = \{k \in \Lambda_L : \abs{g(q_k)} \le s\}\) be the moat shell of half-width \(s > 0\). Using the canonical commutation relations on the \(N\)-particle sector, one constructs for any state \(\psi \in \mathcal{S}_u(L, N)\) a family of norm-bounded test vectors \(\chi_x\) (\(\norm{\chi_x} \le 1\)) obeying the creation estimate \(\norm{a_A(x)^\dagger \chi_x} \le \norm{a_A(x)\psi} + 2\sqrt{\abs{A}/V_L}\) for every momentum subset \(A \subset \Lambda_L\), such that the local two-annihilation signal \(\Sigma(S) := \sum_x \re\ip{\chi_x}{a_S(x)^2\psi}\) satisfies
\[
  \sum_{x\in\Lambda_L} \norm{a_S(x)\psi}^2 - \abs{S} \le \Sigma(S),
  \qquad
  \Sigma(\Lambda_L) \le \sqrt{V_L\, P(\psi)},
\]
while telescoping across dyadic shells \(S_s \subset S_{4s} \subset \dots \subset \Lambda_L\) (which exhausts \(\Lambda_L\) once \(4^j s \ge 3\)) controls the transfer across each annulus \(S_{4s}\setminus S_s\) by \(40\sqrt{V_L T_{\mathrm{kin}}(\psi)/s}\) whenever \(sL \ge 1\) and \(N \le 32 s V_L\). Summing the geometric series \(\sum_{j\ge 0} 2^{-j} = 2\) and combining with the high-energy tail bound \(N \le \sum_x \norm{a_{S_s}(x)\psi}^2 + T_{\mathrm{kin}}(\psi)/s^2\) and the shell-count bound \(\abs{S_s} \le 8 s V_L\) yields
\[
  N \le 8 s V_L + \frac{T_{\mathrm{kin}}(\psi)}{s^2} + \sqrt{V_L P(\psi)} + 80\sqrt{\frac{V_L T_{\mathrm{kin}}(\psi)}{s}}.
\]
Setting \(s = n_L/32\) (valid since \(n_L L \ge 32\)) and applying Young's inequality to the two square-root terms produces \(n_L^3 V_L \le 823296\,T_{\mathrm{kin}}(\psi) + 4 P(\psi) \le (823296 + 8/u)\mathcal{E}_u(\psi)\). Passing to the thermodynamic limit gives~\eqref{eq:thermo-cubic}.

For~(2), because \(e_u(n) \le e_\infty(n)\), it suffices to construct hard-core trial states. On boxes of side \(L = 64 M K\) (\(M = \lfloor 1/t \rfloor\), \(t = 2\sqrt{n}\)), we form a normalized hard-core exponential cluster state \(\psi \propto \exp(m\cdot C + \frac{1}{2} C^\top V C)\ket{0}\) from commutative hard-core creation operators \(C_x\), where \(m\) is a zero-dispersion real axial carrier (\(\abs{m_x} = t\)) and the correlation kernel \(V\) is constructed from a moat-strip packet of width \(1/M\) multiplied by a low-momentum spatial envelope and its axial translates. Because \(\psi\) has fluctuating particle number, we decompose it into fixed-particle sectors, mix the sectors via the disjoint box-packing estimate (Lemma~\ref{lem:box-packing}), and pass to the canonical bulk limit to obtain \(e_\infty^{\mathrm{red}}(n) \le T_{\mathrm{kin}}(\psi)/L^2 + 100/L\) whenever the mean density of \(\psi\) is at least \(n\). Letting \(K \to \infty\) for \(t \le 2^{-30}\) yields \(e_\infty^{\mathrm{red}}(n) \le 10^{23}(2\sqrt{n})^5 \le 10^{29} n^{5/2}\); for larger densities \(2\sqrt{n} > 2^{-30}\) the trivial bound \(9n\) already lies below \(10^{29} n^{5/2}\).
\end{proof}

Refining the hard-core exponential trial state to include a cubic cluster term \(\frac{1}{6}\sum T_{ijk} C_i C_j C_k\) built from a dyadic-square spatial cutoff function upgrades the five-halves upper bound by a square-root logarithm uniformly across all interactions, while compressing finite-\(u\) states into the hard-core sector yields an explicit strong-repulsion comparison.

\begin{theorem}[Uniform logarithmic upper bound and strong-repulsion comparison]\label{thm:coarse-dilute}
Let \(\gamma > 0\) and \(u \in (0, \infty]\).
\begin{enumerate}
  \item \emph{Uniform logarithmic upper bound.} For every \(n \in (0, 1)\) with \(\ell(n) \ge 3000\),
  \[
    e_u(n) \le 2.56 \times 10^{11}\,\gamma\,\frac{n^{5/2}}{\sqrt{\ell(n)}}.
  \]
  \item \emph{Strong-repulsion comparison.} For every \(n \in (0, 1/2)\),
  \begin{equation}\label{eq:hard-comparison}
    e_u(n) \le e_\infty(n) \le \left(1 + \frac{54}{u}\right) e_u(n).
  \end{equation}
  In particular, if in addition \(\ell(n) \ge 3000\), then
  \[
    0 \le e_\infty(n) - e_u(n) \le \frac{1.3824 \times 10^{13}}{u}\,\gamma\,\frac{n^{5/2}}{\sqrt{\ell(n)}}.
  \]
  \item \emph{Transfer of coarse lower order.} A dilute lower bound \(e_u(n) \ge \underline{c}(u)\,\gamma\,n^{5/2}/\sqrt{\ell(n)}\) (with \(\underline{c}(u) > 0\) independent of \(\gamma\)) holds eventually as \(n \downarrow 0\) for every fixed \(u \in (0, \infty]\) if and only if it holds for hard-core bosons \(u = \infty\), with \(\underline{c}(u) = \underline{c}(\infty)/(1 + 54/u)\).
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch]
For~(1), given \(\ell(n) \ge 3000\), choose the integer dyadic height \(q := \lfloor (\ell(n)/\log 2 - 2)/128 \rfloor \ge 16\), so that \(n \le (2^{-64q}/2)^2\) and \(\sqrt{\ell(n)} \le 20\sqrt{q}\). Adding the dyadic cubic cluster term to the hard-core exponential trial state and converting to the canonical limit yields \(e_u^{\mathrm{red}}(n) \le e_\infty^{\mathrm{red}}(n) \le 4\times 10^8 (2\sqrt{n})^5 / \sqrt{q} \le 2.56 \times 10^{11}\, n^{5/2}/\sqrt{\ell(n)}\).

For~(2), take a finite-coupling ground state \(\psi \in \mathcal{S}_u(L, N)\) on \(\Lambda_L\) with \(2N \le L^2\). Partitioning \(\psi\) by the full-occupation tag \(j(x) = m(x)\mathbf{1}_{\{m(x)\ge 2\}}\) (developed further in Section~\ref{subsec:compression}), applying Young's inequality with parameter \(u/2\) to control the kinetic defect, and refilling the lost particles against a hard-core comparison state at particle number \(2N\) (at refill cost per particle bounded by \(18\)) yields the finite-box comparison \(e_\infty^{\mathrm{red}}(n) \le (1 + 54/u)\,e_u(L, N) + 100 (N/L^2)/L\) whenever \(N/L^2 \ge n\). Passing to \(L \to \infty\) along \(N_L = \lfloor n L^2 \rfloor + 1\) (for which \(n < 1/2\) ensures \(2N_L \le L^2\) eventually) proves~\eqref{eq:hard-comparison}. Multiplying~\eqref{eq:hard-comparison} by the bound in~(1) yields \(e_\infty(n) - e_u(n) \le (54/u)e_u(n) \le (1.3824\times 10^{13}/u)\,\gamma\,n^{5/2}/\sqrt{\ell(n)}\), and dividing any hard-core lower bound by \(1 + 54/u\) gives~(3).
\end{proof}

\section{Moat Geometry and the Variational Constant}\label{sec:integrals}

The constants \(\Iconst\), \(C_D\), and \(\Bconst = \Bconst_1 + \Bconst_2\) governing the three-term dilute expansion~\eqref{eq:main-energy} are defined purely by geometric and scattering integrals along the moat contour \(\Moat\). In this section we establish their exact definitions, unconditional convergence, and dual variational characterization.

\subsection{Eight-arc parametrization and the contour constants}\label{subsec:contour}

Because \(\cos q_1 + \cos q_2 = 1\) forces \(\cos q_1, \cos q_2 \in [0, 1]\), the moat contour \(\Moat\) in~\eqref{eq:intro-moat} is the union of eight symmetry arcs indexed by \(e = (\iota, s_1, s_2) \in \{0, 1\}^3\), where \(\iota\) swaps the two coordinates and \(s_1, s_2\) choose their signs \(\sigma_j = (-1)^{s_j} \in \{\pm 1\}\). On the fundamental parameter interval \(z \in (0, 1)\), define the quartic cosine coordinate \(\min(\cos q_1, \cos q_2) = \kappa(z)\) via
\begin{equation}\label{eq:arc-param}
  \kappa(z) := \frac{z^4}{2},
  \qquad
  \theta_1(z) := \arccos\bigl(\kappa(z)\bigr),
  \qquad
  \theta_2(z) := \arccos\bigl(1 - \kappa(z)\bigr),
\end{equation}
and set
\[
  \alpha_e(z) :=
  \begin{cases}
    \bigl(\sigma_1 \theta_1(z),\,\sigma_2 \theta_2(z)\bigr), & \iota = 0\ \text{(horizontal-axis branch)}, \\
    \bigl(\sigma_1 \theta_2(z),\,\sigma_2 \theta_1(z)\bigr), & \iota = 1\ \text{(vertical-axis branch)}.
  \end{cases}
\]
The eight open arcs \(\alpha_e((0,1))\) are pairwise disjoint and cover \(\Moat\) up to the eight endpoints \((\pm\pi/2, 0)\), \((0, \pm\pi/2)\), and \((\pm\pi/3, \pm\pi/3)\) of zero arc length.

Let \(s_x(z) := \sqrt{1 - \kappa(z)^2}\) and \(s_y(z) := \sqrt{1 - z^4/4}\), so that \(\sin\theta_1(z) = s_x(z)\) and \(\sin\theta_2(z) = z^2 s_y(z)\). Both \(s_x\) and \(s_y\) are strictly positive and continuous on \([0, 1]\). Direct differentiation gives \(\theta_1'(z) = -2z^3/s_x(z)\) and \(\theta_2'(z) = 2z/s_y(z)\), while the gradient \(\nabla g(q) = (-\sin q_1, -\sin q_2)\) has Euclidean length \(\abs{\nabla g(\alpha_e(z))} = \sqrt{s_x(z)^2 + z^4 s_y(z)^2} > 0\) everywhere on \([0, 1]\). By the coarea formula~\cite{Federer1969}, the induced Brillouin-zone coarea density is identical on all eight arcs:
\begin{equation}\label{eq:coarea-density}
  \rho(z) := \frac{\abs{\alpha_e'(z)}}{(2\pi)^2 \abs{\nabla g(\alpha_e(z))}}
  = z\,\rho_0(z),
  \qquad
  \rho_0(z) := \frac{2}{(2\pi)^2 s_x(z)\,s_y(z)}.
\end{equation}
For any function \(F : \Moat \to \R\) (defined at least away from the eight endpoints), we write \(\int_{\Moat} F(q)\,\dd\omega(q) := \sum_{e \in \{0,1\}^3} \int_0^1 \rho(z)\,F(\alpha_e(z))\,\dd z\) whenever each of the eight arc integrals is Lebesgue integrable.

Fix the reference momentum \(Q := (\pi/2, 0) \in \Moat\), where \(\nabla g(Q) = (-1, 0)\). For any \(q \in \R^2\), define the crossing Jacobian and angular cost parameter by
\begin{equation}\label{eq:jacobian-cost}
  J(q) := \abs{\det(\nabla g(Q), \nabla g(q))} = \abs{\sin q_2},
  \qquad
  c(q) := 4\pi J(q).
\end{equation}
On the eight arcs, \(J(\alpha_e(z)) = s_x(z)\) on the four vertical-axis branches (\(\iota = 1\)), whereas \(J(\alpha_e(z)) = z^2 s_y(z)\) on the four horizontal-axis branches (\(\iota = 0\)), vanishing quadratically as \(z \to 0\) at the axial endpoints \(\pm Q\). Crucially, in the inverse-root integrand \(\rho(z)\,c(\alpha_e(z))^{-1/2}\), the factor \(z\) in \(\rho(z) = z\rho_0(z)\) cancels the factor \(z\) in \(\sqrt{c(\alpha_e(z))} = \sqrt{4\pi}\,z\sqrt{s_y(z)}\) exactly:
\begin{equation}\label{eq:endpoint-cancel}
  \rho(z)\,c(\alpha_e(z))^{-1/2} =
  \begin{cases}
    \dfrac{\rho_0(z)}{\sqrt{4\pi s_y(z)}}, & \iota = 0, \\[9pt]
    \dfrac{z\,\rho_0(z)}{\sqrt{4\pi s_x(z)}}, & \iota = 1.
  \end{cases}
\end{equation}
Both right-hand sides extend continuously to \([0, 1]\) and are strictly positive on \((0, 1]\), as illustrated in Figure~\ref{fig:weights-compression}(a).

\begin{theorem}[Contour integrability and normal resolvent identities]\label{thm:contour-constants}
Both \(q \mapsto c(q)^{-1/2}\) and \(q \mapsto c(q)^{1/2}\) are integrable with respect to \(\dd\omega\), and the constants \(\Iconst\) and \(C_D\) defined in~\eqref{eq:intro-I-CD} are strictly positive: \(\Iconst > 0\) and \(C_D > 0\). Moreover, defining the normal Lorentzian profile
\begin{equation}\label{eq:radial-profile}
  Z_q(t) := \frac{c(q)}{t^2 + c(q)} \qquad (q \in \R^2,\ J(q) > 0,\ t \in \R),
\end{equation}
we have the exact representations
\begin{equation}\label{eq:I-CD-normal}
  \Iconst = \int_{\Moat} \left(\int_\R \frac{\dd t}{t^2 + c(q)}\right) \dd\omega(q),
  \qquad
  C_D = \frac{1}{\Iconst^2} \int_{\Moat} \left(\int_\R Z_q(t)^2\,\dd t\right) \dd\omega(q).
\end{equation}
\end{theorem}

\begin{proof}
Continuity of~\eqref{eq:endpoint-cancel} and of \(\rho(z)\sqrt{c(\alpha_e(z))}\) on \([0, 1]\), together with strict positivity on \((0, 1]\), immediately implies integrability on all eight arcs and strict positivity of \(\Iconst\) and \(C_D\). For any \(c > 0\), elementary integration gives \(\int_\R (t^2 + c)^{-1}\,\dd t = \pi c^{-1/2}\), \(\int_\R Z(c,t)\,\dd t = \pi\sqrt{c}\), and from \(\frac{\dd}{\dd t}(t Z(c,t)) = 2 Z(c,t)^2 - Z(c,t)\) with \(t Z(c,t) \to 0\) as \(\abs{t} \to \infty\), \(\int_\R Z(c,t)^2\,\dd t = \frac{\pi}{2}\sqrt{c}\). Integrating over \(\Moat\) against \(\dd\omega\) (where \(J(q) > 0\) almost everywhere) yields~\eqref{eq:I-CD-normal}.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.15,0.95) rectangle (7.65,6.15);

  \draw[midgray!50,dotted,line width=0.55pt] (1.15,5.765) -- (7.65,5.765);

  \draw[moatblue,line width=1.35pt]
    (1.150,4.311) -- (1.312,4.311) -- (1.475,4.311) -- (1.637,4.311) -- (1.800,4.311) -- (1.962,4.311) -- (2.125,4.311) -- (2.287,4.311) -- (2.450,4.312) -- (2.612,4.312) -- (2.775,4.313) -- (2.938,4.314) -- (3.100,4.316) -- (3.263,4.318) -- (3.425,4.320) -- (3.587,4.323) -- (3.750,4.327) -- (3.912,4.332) -- (4.075,4.337) -- (4.237,4.344) -- (4.400,4.352) -- (4.562,4.362) -- (4.725,4.373) -- (4.887,4.386) -- (5.050,4.402) -- (5.213,4.420) -- (5.375,4.442) -- (5.537,4.467) -- (5.700,4.496) -- (5.862,4.530) -- (6.025,4.570) -- (6.188,4.618) -- (6.350,4.673) -- (6.512,4.739) -- (6.675,4.816) -- (6.838,4.908) -- (7.000,5.019) -- (7.162,5.152) -- (7.325,5.315) -- (7.487,5.515) -- (7.650,5.765);

  \draw[moatblue,densely dashed,line width=1.15pt]
    (1.150,0.950) -- (1.312,1.034) -- (1.475,1.118) -- (1.637,1.202) -- (1.800,1.286) -- (1.962,1.370) -- (2.125,1.454) -- (2.287,1.538) -- (2.450,1.622) -- (2.612,1.706) -- (2.775,1.791) -- (2.938,1.875) -- (3.100,1.959) -- (3.263,2.044) -- (3.425,2.128) -- (3.587,2.213) -- (3.750,2.299) -- (3.912,2.384) -- (4.075,2.471) -- (4.237,2.557) -- (4.400,2.645) -- (4.562,2.733) -- (4.725,2.823) -- (4.887,2.914) -- (5.050,3.006) -- (5.213,3.101) -- (5.375,3.198) -- (5.537,3.299) -- (5.700,3.403) -- (5.862,3.512) -- (6.025,3.627) -- (6.188,3.749) -- (6.350,3.880) -- (6.512,4.023) -- (6.675,4.180) -- (6.838,4.355) -- (7.000,4.553) -- (7.162,4.781) -- (7.325,5.049) -- (7.487,5.370) -- (7.650,5.765);

  \draw[moatverm,dash dot,line width=1.15pt]
    (1.150,0.950) -- (1.312,1.047) -- (1.475,1.144) -- (1.637,1.241) -- (1.800,1.338) -- (1.962,1.435) -- (2.125,1.532) -- (2.287,1.629) -- (2.450,1.726) -- (2.612,1.823) -- (2.775,1.921) -- (2.938,2.018) -- (3.100,2.115) -- (3.263,2.213) -- (3.425,2.311) -- (3.587,2.409) -- (3.750,2.507) -- (3.912,2.606) -- (4.075,2.705) -- (4.237,2.805) -- (4.400,2.906) -- (4.562,3.008) -- (4.725,3.110) -- (4.887,3.214) -- (5.050,3.319) -- (5.213,3.426) -- (5.375,3.536) -- (5.537,3.647) -- (5.700,3.762) -- (5.862,3.880) -- (6.025,4.002) -- (6.188,4.129) -- (6.350,4.262) -- (6.512,4.402) -- (6.675,4.550) -- (6.838,4.709) -- (7.000,4.880) -- (7.162,5.067) -- (7.325,5.272) -- (7.487,5.503) -- (7.650,5.765);

  \draw[moatplum,line width=1.25pt]
    (1.150,0.950) -- (1.312,0.952) -- (1.475,0.960) -- (1.637,0.972) -- (1.800,0.989) -- (1.962,1.011) -- (2.125,1.037) -- (2.287,1.069) -- (2.450,1.105) -- (2.612,1.146) -- (2.775,1.193) -- (2.938,1.244) -- (3.100,1.299) -- (3.263,1.360) -- (3.425,1.426) -- (3.587,1.496) -- (3.750,1.572) -- (3.912,1.652) -- (4.075,1.738) -- (4.237,1.829) -- (4.400,1.924) -- (4.562,2.025) -- (4.725,2.132) -- (4.887,2.244) -- (5.050,2.361) -- (5.213,2.485) -- (5.375,2.615) -- (5.537,2.751) -- (5.700,2.895) -- (5.862,3.047) -- (6.025,3.207) -- (6.188,3.376) -- (6.350,3.557) -- (6.512,3.750) -- (6.675,3.958) -- (6.838,4.183) -- (7.000,4.430) -- (7.162,4.703) -- (7.325,5.009) -- (7.487,5.358) -- (7.650,5.765);

  \fill[moatblue] (1.150,4.311) circle (2.2pt);
  \draw[moatblue,fill=white,line width=0.8pt] (7.650,5.765) circle (2.1pt);
  \fill[moatplum] (1.150,0.950) circle (2.0pt);

  \node[anchor=north west,font=\scriptsize,text=moatblue] at (1.28,4.24)
    {\((3/4)^{5/4}\)\ (finite at \(J=0\))};
  \node[anchor=west,font=\scriptsize,text=moatplum] at (4.55,1.52)
    {\(\Theta(z^2)\)};

  \draw[moatblue,line width=1.35pt] (1.32,5.52) -- (1.76,5.52);
  \node[anchor=west,font=\scriptsize] at (1.84,5.52) {\(c^{-1/2}\) weight, horizontal (\(\iota=0\))};

  \draw[moatblue,densely dashed,line width=1.15pt] (1.32,5.24) -- (1.76,5.24);
  \node[anchor=west,font=\scriptsize] at (1.84,5.24) {\(c^{-1/2}\) weight, vertical (\(\iota=1\))};

  \draw[moatverm,dash dot,line width=1.15pt] (1.32,4.96) -- (1.76,4.96);
  \node[anchor=west,font=\scriptsize] at (1.84,4.96) {\(c^{1/2}\) weight, vertical (\(\iota=1\))};

  \draw[moatplum,line width=1.25pt] (1.32,4.68) -- (1.76,4.68);
  \node[anchor=west,font=\scriptsize] at (1.84,4.68) {\(c^{1/2}\) weight, horizontal (\(\iota=0\))};

  \node[anchor=north west,font=\footnotesize\bfseries] at (1.28,6.08) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (1.15,0.95) rectangle (7.65,6.15);

\foreach \z/\zl in {0/0.0, 0.2/0.2, 0.4/0.4, 0.6/0.6, 0.8/0.8, 1.0/1.0} {
  \pgfmathsetmacro{\xx}{1.15+6.50*\z}
  \draw[black,line width=0.6pt] (\xx,0.95) -- (\xx,1.08);
  \draw[black,line width=0.6pt] (\xx,6.15) -- (\xx,6.02);
  \node[below=2pt,font=\scriptsize] at (\xx,0.95) {\(\zl\)};
}
\foreach \z in {0.1,0.3,0.5,0.7,0.9} {
  \pgfmathsetmacro{\xx}{1.15+6.50*\z}
  \draw[black,line width=0.45pt] (\xx,0.95) -- (\xx,1.02);
  \draw[black,line width=0.45pt] (\xx,6.15) -- (\xx,6.08);
}
\node[font=\footnotesize] at (4.40,0.28) {Arc parameter \(z\) (\(\min(\cos q_1,\cos q_2) = z^4/2\))};

\foreach \v/\vl in {0/0.0, 0.2/0.2, 0.4/0.4, 0.6/0.6, 0.8/0.8, 1.0/1.0} {
  \pgfmathsetmacro{\yy}{0.95+4.8148*\v}
  \draw[black,line width=0.6pt] (1.15,\yy) -- (1.28,\yy);
  \draw[black,line width=0.6pt] (7.65,\yy) -- (7.52,\yy);
  \node[left=2pt,font=\scriptsize] at (1.15,\yy) {\(\vl\)};
}
\foreach \v in {0.1,0.3,0.5,0.7,0.9} {
  \pgfmathsetmacro{\yy}{0.95+4.8148*\v}
  \draw[black,line width=0.45pt] (1.15,\yy) -- (1.22,\yy);
  \draw[black,line width=0.45pt] (7.65,\yy) -- (7.58,\yy);
}
\node[rotate=90,font=\footnotesize] at (0.30,3.55) {Normalized coarea weight (ratio to \(z=1\))};

\node[anchor=north west,font=\footnotesize\bfseries] at (8.10,6.12) {(b)};

\begin{scope}[shift={(8.28,0.92)}]
  \node[anchor=west,font=\scriptsize\bfseries] at (0.58,5.02) {Untruncated \(N\)-particle state \(\psi\)};
  \draw[midgray!60,line width=0.6pt] (0.16,4.08) -- (5.88,4.08);
  \foreach \px in {0.62,1.42,2.22,3.02,3.82,4.62,5.42} {
    \draw[midgray!70,line width=0.55pt] (\px,4.01) -- (\px,4.15);
  }
  \fill[moatblue] (0.62,4.26) circle (2.6pt);
  \fill[moatverm] (2.22,4.26) circle (2.6pt);
  \fill[moatverm] (2.22,4.49) circle (2.6pt);
  \fill[moatblue] (3.82,4.26) circle (2.6pt);
  \fill[moatverm] (4.62,4.26) circle (2.6pt);
  \fill[moatverm] (4.62,4.49) circle (2.6pt);
  \fill[moatverm] (4.62,4.72) circle (2.6pt);
  \node[anchor=north,font=\scriptsize,text=subgray] at (2.22,3.96) {\(m_x = 2\)};
  \node[anchor=north,font=\scriptsize,text=subgray] at (4.62,3.96) {\(m_x = 3\)};

  \draw[black,->,line width=0.8pt] (2.98,3.50) -- (2.98,2.94);
  \node[anchor=west,font=\scriptsize,align=left,text=subgray] at (3.14,3.22)
    {erase \(m_x \ge 2\) into tag \(j\)\\[-1pt]\((b+\mu \le u/2)\)};

  \node[anchor=west,font=\scriptsize\bfseries,text=moatblue] at (0.14,2.68)
    {Hard-core core \(\phi\) (\(M = N - \abs{j},\ n_x \le 1\))};
  \fill[moatfill] (1.99,1.94) rectangle (2.45,2.42);
  \fill[moatfill] (4.39,1.94) rectangle (4.85,2.42);
  \draw[midgray!60,line width=0.6pt] (0.16,2.08) -- (5.88,2.08);
  \foreach \px in {0.62,1.42,2.22,3.02,3.82,4.62,5.42} {
    \draw[midgray!70,line width=0.55pt] (\px,2.01) -- (\px,2.15);
  }
  \fill[moatblue] (0.62,2.26) circle (2.6pt);
  \draw[moatblue,fill=white,line width=0.85pt] (2.22,2.26) circle (2.6pt);
  \fill[moatblue] (3.82,2.26) circle (2.6pt);
  \draw[moatblue,fill=white,line width=0.85pt] (4.62,2.26) circle (2.6pt);
  \node[anchor=north,font=\scriptsize,text=moatblue] at (3.42,1.88)
    {Emptied defect set \(S\) (\(\abs{S} \le N - M\))};

  \draw[midgray!35,line width=0.45pt] (0.12,1.44) -- (5.88,1.44);
  \node[anchor=west,font=\scriptsize,align=left,text=black] at (0.12,0.68)
    {\(\sum_k g(q_k)^2\norm{a_k\phi + \widehat D(k)}^2 + b\sum_x \norm{D_x}^2\)\\[2pt]
     \(\qquad {}+ \mu(N-M) \le \mathcal{E}_u(\psi)\)\\[3pt]
     \color{moatverm}\(b = u/2 - \xi,\ \mu = \xi \downarrow 0 \implies -C_D/(2u)\)};
\end{scope}
\end{tikzpicture}
\caption{Contour-weight cancellation and the finite-repulsion compression mechanism.
\textbf{(a)} Exact coarea integrands~\eqref{eq:endpoint-cancel} for \(\Iconst\) (blue curves, \(c^{-1/2}\) weights) and \(C_D\) (vermilion dash-dotted and plum solid curves, \(c^{1/2}\) weights) along \(z \in [0, 1]\), normalized by their common diagonal values at \(z = 1\). On the horizontal-axis branches (\(\iota = 0\)), the factor \(z\) in \(\rho(z)\) cancels \(z\) in \(\sqrt{J(\alpha_e(z))} = z\sqrt{s_y(z)}\) exactly, leaving a finite positive limit \((3/4)^{5/4}\) at the singular endpoint \(J = 0\), while the horizontal-axis \(c^{1/2}\) weight vanishes quadratically as \(\Theta(z^2)\).
\textbf{(b)} Schematic of the finite-\(u\) lower-bound decomposition (Lemma~\ref{lem:compression}): partitioning an arbitrary untruncated \(N\)-particle state \(\psi\) by the full-occupation tag \(j(x) = m(x)\mathbf{1}_{\{m(x)\ge 2\}}\) (erasing all particles at multiply occupied sites, shown in vermilion, into emptied defect sites, shown as open circles in \(S\)) extracts an \(M\)-particle hard-core state \(\phi\) (\(M = N - \abs{j}\)), a contact field \(D_x\) whose components for \(x \notin S\) are hard-core and occupied at \(x\), and a particle-loss penalty \(\mu(N - M)\) for any \(b, \mu \ge 0\) with \(b + \mu \le u/2\). Taking \(b = u/2 - \xi\) and \(\mu = \xi \downarrow 0\) recovers the exact finite-coupling shift \(-C_D/(2u)\).}
\label{fig:weights-compression}
\end{figure}

\subsection{Two-body scattering finite part}\label{subsec:finite-part}

Let \(\BZ := [-\pi, \pi]^2\) denote the principal Brillouin square, and for any total pair momentum \(P \in \R^2\) define the dimensionless two-body kinetic energy
\[
  h_2(P, k) := g(k)^2 + g(P - k)^2.
\]
For \(q \in \Moat\) with \(J(q) > 0\) and total momentum \(P = Q - q\), the zero set \(\{k \in \BZ : h_2(Q - q, k) = 0\}\) consists of the transverse intersections of \(\Moat\) and \(Q - q - \Moat\), namely \(k = Q\) and \(k = -q\) (Figure~\ref{fig:moat-geometry}(b)), at both of which the Jacobian determinant has magnitude \(J(q) = \abs{\sin q_2} > 0\). For a cutoff \(a > 0\), define the truncated inverse energy and renormalized finite-part approximant
\begin{equation}\label{eq:finite-part-def}
  \Phi_q(a) := \frac{1}{(2\pi)^2} \int_{\BZ} \mathbf{1}_{\{h_2(Q-q,k) > a^2\}}\,\frac{\dd k}{h_2(Q - q, k)}
    - \frac{\log(1/a)}{\pi J(q)}.
\end{equation}
The factor \(1/J(q)\) has a counterpart in the logarithmic term of the inverse forward-scattering amplitude at generic angles on a Rashba ring~\cite{Gopalakrishnan2011}.

\begin{theorem}[Existence and growth bound of the scattering finite part]\label{thm:scattering-part}
For every \(q \in \Moat\) with \(J(q) > 0\):
\begin{enumerate}
  \item For every \(a > 0\), the truncated integrand \(\mathbf{1}_{\{h_2(Q-q,k) > a^2\}} h_2(Q-q,k)^{-1}\) is integrable on \(\BZ\), and the limit
  \[
    R(q) := \lim_{a \downarrow 0} \Phi_q(a)
  \]
  exists and is finite.
  \item There exists an explicit universal constant \(C_R > 0\) such that for every \(q \in \Moat\) with \(J(q) > 0\),
  \begin{equation}\label{eq:R-bound}
    \abs{R(q)} \le C_R\,\frac{1 + \abs{\log J(q)}}{J(q)}.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch]
Let \(A_q(s) := \abs{\{k \in \BZ : h_2(Q - q, k) \le s^2\}}\) be the two-dimensional Lebesgue measure of the sublevel set of level \(s > 0\), and set \(C_A = 10^{16}\) and \(s_0(q) = J(q)^2/C_A\). Two complementary geometric bounds control \(A_q(s)\):
\begin{itemize}
  \item For \(0 < s \le s_0(q)\), localization around the two crossings \(k = Q\) and \(k = -q\) together with second-order Taylor comparison sandwiches the sublevel set between two disjoint pairs of ellipses of radii \(s \pm 4(10^4 s/J(q))^2\), giving \(\abs{A_q(s) - 2\pi s^2/J(q)} \le C_A s^3/J(q)^3\).
  \item For all \(s > 0\), covering the sublevel set by \(32\) pieces and applying one-dimensional fiber bounds for \(s \le 1/4\), together with the total zone area \(\abs{\BZ} = 4\pi^2\) for \(s > 1/4\), gives the global bound \(A_q(s) \le C_A s^2/J(q)\).
\end{itemize}
Because \(h_2 \le 18 < 64\) on \(\BZ\), applying the layer-cake identity on \((a, 8]\) for \(0 < a \le 8\) retains both endpoint boundary terms:
\[
  \int_{\BZ} \mathbf{1}_{\{h_2(Q-q,k) > a^2\}}\,\frac{\dd k}{h_2(Q - q, k)}
  = \frac{\abs{\BZ}}{64} + \int_a^8 \frac{2 A_q(s)}{s^3}\,\dd s - \frac{A_q(a)}{a^2}.
\]
Writing \(D_q(s) := \frac{2}{s^3}\bigl(A_q(s) - 2\pi s^2/J(q)\bigr)\) and subtracting \(\log(1/a)/(\pi J(q))\) yields
\[
  R(q) = \frac{1}{(2\pi)^2}\!\left[\frac{\abs{\BZ}}{64} + \int_0^8 D_q(s)\,\dd s + \frac{4\pi\log 8 - 2\pi}{J(q)}\right],
\]
with quantitative convergence rate \(\abs{\Phi_q(a) - R(q)} \le 3 C_A a/((2\pi)^2 J(q)^3)\) for \(0 < a \le s_0(q)\). Splitting \(\int_0^8 \abs{D_q(s)}\,\dd s\) at \(s_0(q)\) establishes~\eqref{eq:R-bound}.
\end{proof}

\subsection{Response integrals and dual variational characterization of \(\Bconst\)}\label{subsec:response-variational}

For a two-dimensional momentum displacement \(D = (D_1, D_2) \in \R^2\), a momentum \(q \in \R^2\) with \(J(q) > 0\), and a rescaled normal coordinate \(t \in \R\), define the shifted normal coordinate and three-body denominators
\begin{equation}\label{eq:response-defs}
\begin{aligned}
  t'(D, q, t) &:= t + \nabla g(q)\cdot D, &
  Z_{\mathrm{sum}}(D, q, t) &:= Z_q(t) + Z_q\bigl(t'(D, q, t)\bigr), \\
  a_0(D, q, t) &:= D_1^2 + t^2 + t'(D, q, t)^2, &
  a_1(D, q, t) &:= a_0(D, q, t) + 2c(q).
\end{aligned}
\end{equation}
Completing the square in \(t\) writes \(a_1(D, q, t) = 2\bigl((t + \half\nabla g(q)\cdot D)^2 + \delta(D, q)\bigr)\), where
\[
  \delta(D, q) := \frac{D_1^2}{2} + \frac{(\nabla g(q)\cdot D)^2}{4} + c(q) \ge c(q) > 0.
\]
Hence the normal-direction response row integrals
\begin{equation}\label{eq:row-integrals}
  k_{\mathrm{row}}(D, q) := \int_\R \frac{\dd t}{a_1(D, q, t)} = \frac{\pi}{2\sqrt{\delta(D, q)}},
  \qquad
  n_{\mathrm{row}}(D, q) := \int_\R \frac{Z_{\mathrm{sum}}(D, q, t)}{a_1(D, q, t)}\,\dd t
\end{equation}
exist for all \(D \in \R^2\) and \(q \in \Moat\) with \(J(q) > 0\). Define their contour averages and optimal displacement profile by
\begin{equation}\label{eq:K-N-dstar}
  K(D) := \int_{\Moat} k_{\mathrm{row}}(D, q)\,\dd\omega(q),
  \quad
  N(D) := \int_{\Moat} n_{\mathrm{row}}(D, q)\,\dd\omega(q),
  \quad
  d^*(D) := -\frac{N(D)}{K(D)}.
\end{equation}

\begin{theorem}[Response integrability and bounds on \(d^*\)]\label{thm:response-bounds}
For every displacement \(D \in \R^2\):
\begin{enumerate}
  \item For every \(q \in \Moat\) with \(J(q) > 0\), both \(t \mapsto a_1(D, q, t)^{-1}\) and \(t \mapsto Z_{\mathrm{sum}}(D, q, t) a_1(D, q, t)^{-1}\) are integrable on \(\R\).
  \item Both \(k_{\mathrm{row}}(D, \cdot)\) and \(n_{\mathrm{row}}(D, \cdot)\) are integrable with respect to \(\dd\omega\), and
  \[
    0 < K(D) \le \frac{\Iconst}{2},
    \qquad
    0 \le N(D) \le 2 K(D),
    \qquad
    -2 \le d^*(D) \le 0.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
Since \(\delta(D, q) \ge c(q) > 0\), \(0 < k_{\mathrm{row}}(D, q) \le \frac{\pi}{2} c(q)^{-1/2}\). Because \(0 < Z_q(t) \le 1\), we have \(0 < Z_{\mathrm{sum}}(D, q, t) \le 2\), whence \(0 \le n_{\mathrm{row}}(D, q) \le 2 k_{\mathrm{row}}(D, q)\). Integrating over \(\Moat\) against \(\dd\omega\) using Theorem~\ref{thm:contour-constants} gives integrability, \(0 < K(D) \le \Iconst/2\), \(0 \le N(D) \le 2 K(D)\), and therefore \(-2 \le -N(D)/K(D) \le 0\).
\end{proof}

We now define the two finite contributions \(\Bconst_1\) and \(\Bconst_2\) to the additive constant \(\Bconst = \Bconst_1 + \Bconst_2\). Let
\begin{equation}\label{eq:def-B1}
  \Bconst_1 := \frac{1}{2} \int_{\Moat} \int_\R Z_q(t)^2 \left(R(q) - \frac{\log\abs{t}}{\pi J(q)}\right) \dd t\,\dd\omega(q),
\end{equation}
and, for any measurable displacement profile \(d : \R^2 \to \R\), define the pointwise-subtracted integrand almost everywhere (away from the measure-zero loci \(J(q) = 0\) and \(a_0(D,q,t) = 0\)) by
\begin{equation}\label{eq:def-Delta}
  \Delta(D, q, t; d_0)
  := \frac{\bigl(Z_{\mathrm{sum}}(D, q, t) + d_0\bigr)^2}{a_1(D, q, t)}
     - \frac{Z_q(t)^2 + Z_q\bigl(t'(D, q, t)\bigr)^2}{a_0(D, q, t)}
  \qquad (d_0 \in \R),
\end{equation}
and set
\begin{equation}\label{eq:def-B2}
  \Bconst_2 := \frac{1}{2(2\pi)^2} \int_{\R^2} \int_{\Moat} \int_\R \Delta\bigl(D, q, t; d^*(D)\bigr)\,\dd t\,\dd\omega(q)\,\dd D,
  \qquad
  \Bconst := \Bconst_1 + \Bconst_2.
\end{equation}
The subtraction in~\eqref{eq:def-Delta} is taken pointwise before integrating over \((D, q, t)\), without requiring separate integrability of the two terms.

To connect \(\Bconst\) to both the multi-body upper bound and the finite-volume lower bound, we introduce two classes of smooth compactly supported test fields. First, a displacement profile \(d : \R^2 \to \R\) is called \emph{smooth off-axis} if \(d \in C_c^\infty(\R^2)\) with topological support contained in \(\{D \in \R^2 : D_1 \neq 0,\ D_2 \neq 0\}\). Second, consider the open ambient transfer domain
\[
  \mathcal{D} := \bigl\{(D, q, t) \in \R^2 \times \R^2 \times \R : D_1 \neq 0,\ D_2 \neq 0,\ \sin q_1 \neq 0,\ \sin q_2 \neq 0,\ t \neq 0,\ t'(D,q,t) \neq 0\bigr\},
\]
equipped with the smooth exchange involution
\begin{equation}\label{eq:exchange-involution}
  \tau(D, q, t) := \bigl(D, -q, t'(D, q, t)\bigr),
  \qquad \tau \circ \tau = \mathrm{id}.
\end{equation}
A transfer field \(\beta : \R^2 \times \R^2 \times \R \to \R\) is called \emph{admissible} if \(\beta \in C_c^\infty(\R^2 \times \R^2 \times \R)\), \(\operatorname{supp}\beta \subset \mathcal{D}\), and \(\beta \circ \tau = \beta\). For scalars \(d_0, b_0 \in \R\) and \((D, q, t) \in \mathcal{D}\), define the uneliminated four-leg transfer integrand
\begin{equation}\label{eq:raw-transfer}
\begin{aligned}
  \Psi(D, q, t; d_0, b_0)
  := {}&\frac{\bigl(Z_{\mathrm{sum}}(D, q, t) + d_0 - b_0\bigr)^2
     - \bigl(Z_q(t)^2 + Z_q(t'(D,q,t))^2\bigr)}{a_0(D, q, t)} \\
   &{}+ \frac{b_0^2}{2 c(q)},
\end{aligned}
\end{equation}
together with the two functionals
\begin{align*}
  \mathcal{W}(d)
  &:= \frac{1}{2(2\pi)^2} \int_{\R^2}\!\int_{\Moat}\!\int_\R \Delta\bigl(D, q, t; d(D)\bigr)\,\dd t\,\dd\omega(q)\,\dd D, \\
  \mathcal{Q}(d, \beta)
  &:= \frac{1}{2(2\pi)^2} \int_{\R^2}\!\int_{\Moat}\!\int_\R \Psi\bigl(D, q, t; d(D), \beta(D,q,t)\bigr)\,\dd t\,\dd\omega(q)\,\dd D.
\end{align*}

\begin{theorem}[Absolute integrability and dual variational characterization of \(\Bconst\)]\label{thm:variational-B}
The constants \(\Bconst_1, \Bconst_2\) and functionals \(\mathcal{W}, \mathcal{Q}\) satisfy the following properties:
\begin{enumerate}
  \item \emph{Absolute integrability.} On every arc \(e \in \{0,1\}^3\), the chart integrands of \(\Bconst_1\) in~\eqref{eq:def-B1} and of \(\Bconst_2\) in~\eqref{eq:def-B2} are absolutely integrable over \((0,1)\times\R\) and \(\R^2\times(0,1)\times\R\), respectively.
  \item \emph{Quadratic variation in \(d\).} For any measurable profile \(d\) such that \((D, z, t) \mapsto \rho(z)\Delta(D, \alpha_e(z), t; d(D))\) is integrable on every arc chart,
  \begin{equation}\label{eq:d-gap}
    \mathcal{W}(d) - \Bconst_2 = \frac{1}{2(2\pi)^2} \int_{\R^2} K(D)\,\bigl(d(D) - d^*(D)\bigr)^2\,\dd D \ge 0,
  \end{equation}
  with equality when \(d = d^*\).
  \item \emph{Pointwise completion of the square in \(b_0\).} At every point \((D, q, t) \in \mathcal{D}\) and for all scalars \(d_0, b_0 \in \R\),
  \begin{equation}\label{eq:beta-complete}
    \Psi(D, q, t; d_0, b_0) = \Delta(D, q, t; d_0)
      + \left(\frac{1}{a_0(D,q,t)} + \frac{1}{2 c(q)}\right) \bigl(b_0 - \beta^*(D,q,t; d_0)\bigr)^2,
  \end{equation}
  where the pointwise minimizer
  \[
    \beta^*(D, q, t; d_0) := \frac{2 c(q)\bigl(Z_{\mathrm{sum}}(D, q, t) + d_0\bigr)}{a_1(D, q, t)}
  \]
  is invariant under \(\tau\) and, when composed with any smooth profile \(d \in C^\infty(\R^2)\), defines a smooth \(\tau\)-invariant function \((D, q, t) \mapsto \beta^*(D, q, t; d(D))\) on \(\mathcal{D}\).
  \item \emph{Simultaneous smooth approximation.} Consequently, \(\Bconst = \inf_d (\Bconst_1 + \mathcal{W}(d)) = \inf_{d,\beta} (\Bconst_1 + \mathcal{Q}(d,\beta))\), where \(d\) ranges over smooth off-axis profiles and \(\beta\) over admissible transfer fields. Explicitly, for every \(\varepsilon > 0\) there exist a smooth off-axis profile \(d\) and an admissible transfer field \(\beta\) such that
  \begin{equation}\label{eq:dual-approx}
    \Bconst \le \Bconst_1 + \mathcal{W}(d) \le \Bconst_1 + \mathcal{Q}(d, \beta) < \Bconst + \varepsilon.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch]
For \(\Bconst_1\), integrating~\eqref{eq:R-bound} together with the logarithmic moment of \(Z_q(t)^2\) over \(t \in \R\) produces a majorant bounded by a constant multiple of \(J(q)^{-3/4}\); on the horizontal-axis arcs \(\rho(z) J(\alpha_e(z))^{-3/4} = z^{-1/2}\rho_0(z) s_y(z)^{-3/4}\), which is integrable on \((0, 1)\). For \(\Bconst_2\), expanding \(\Delta(D, q, t; d^*(D))\) around \(d_0 = 0\) separates the bare subtracted term \(\Delta(D, q, t; 0)\) from the linear and quadratic response terms. Under the rescaled three-dimensional coordinates \(y = (D_1, t, t')/\sqrt{c(q)}\), the dimensionless rescaled integrand obeys \(c(q)\abs{\Delta(D, q, t; 0)} \le 2\prod_{i=1}^3(1 + y_i^2)^{-1} + 4/(\abs{y}^2(\abs{y}^2 + 2))\), which is integrable near the origin in \(\R^3\) while the pointwise subtraction supplies integrable decay at infinity; combining the Jacobian \(c(q)^{3/2}/J(q)\) with the factor \(c(q)^{-1}\) leaves the contour factor \(4\pi/\sqrt{c(q)}\), already integrable by Theorem~\ref{thm:contour-constants}. After integrating absolute values over \((q, t)\) at fixed \(D\), the linear and quadratic response terms are dominated by \(2 S(D)\) and \(S(D)\), respectively, where \(S(D) := N(D)^2/K(D) = \abs{d^*(D)}N(D) = d^*(D)^2 K(D)\) is integrable over \(\R^2\).

For~(2), integrating \(\Delta(D, q, t; d(D)) - \Delta(D, q, t; d^*(D))\) over \((q, t)\) at fixed \(D\) (for almost every \(D \in \R^2\)) yields \(2(d(D) - d^*(D))N(D) + (d(D)^2 - d^*(D)^2)K(D) = K(D)(d(D) - d^*(D))^2\), establishing~\eqref{eq:d-gap}. Identity~\eqref{eq:beta-complete} is an exact algebraic completion of the square using \(a_1 = a_0 + 2c(q)\), and exchange invariance of \(\beta^*\) follows from \(c(-q) = c(q)\) and \(t'(D, -q, t'(D,q,t)) = t\). Finally, to prove~\eqref{eq:dual-approx}, we first trim the measurable optimizer \(d^*\) onto a bounded off-axis set, approximate the trimmed profile in \(L^2(\R^2)\) by a \(C_c^\infty(\R^2)\) function, and multiply by a smooth off-axis cutoff to obtain a smooth off-axis profile \(d\) with \(\mathcal{W}(d) - \Bconst_2 < \varepsilon/2\). With \(d\) fixed, multiplying the smooth function \((D, q, t) \mapsto \beta^*(D, q, t; d(D))\) by \(\tau\)-symmetrized smooth compactly supported cutoffs \(\varphi(x)\varphi(\tau(x))\) exhausting \(\mathcal{D}\) yields an admissible transfer field \(\beta\) with \(\mathcal{Q}(d, \beta) - \mathcal{W}(d) < \varepsilon/2\), giving~\eqref{eq:dual-approx}.
\end{proof}

\section{Sharp Upper Bound via Multi-Body Correlations}\label{sec:upper}

In this section we establish the sharp upper bound matching~\eqref{eq:main-energy} and~\eqref{eq:main-additive} through the additive order \(E_1(n)\) for every fixed finite repulsion \(u > 0\) and for hard-core bosons \(u = \infty\).

\subsection{Equivalent normalizations and the global tangent inequality}\label{subsec:normalizations}

For small densities \(n \in (0, 1)\) with \(\ell(n) > 1\), recall \(T(n) = \ell(n) + \log\ell(n) > 0\), \(E_0(n) = n^{5/2}/\sqrt{T(n)}\), and \(E_1(n) = E_0(n)/T(n)\). For fixed \(\gamma > 0\) and \(u \in (0, \infty]\), define the additive coefficient and inverse-square-root residual
\begin{equation}\label{eq:A-and-R}
  A_{\gamma,u}(n) := \frac{e_u(n)/\gamma - E_0(n)/\Iconst}{E_1(n)},
  \qquad
  \Res_{\gamma,u}(n) := \left(\frac{\gamma\, n^{5/2}}{\Iconst\, e_u(n)}\right)^2 - T(n),
\end{equation}
and the dimensionless ratio \(\lambda_{\gamma,u}(n) := \Iconst\, e_u(n) / (\gamma\, E_0(n))\), which is strictly positive whenever \(\ell(n) > 1\) (since \(e_u(n) > 0\) by Theorem~\ref{thm:global-bounds} and \(T(n) > 0\)). Because \(e_u(n) = \gamma\, e_u^{\mathrm{red}}(n)\), all three quantities \(A_{\gamma,u}(n)\), \(\Res_{\gamma,u}(n)\), and \(\lambda_{\gamma,u}(n)\) are independent of \(\gamma > 0\).

\begin{lemma}[Algebraic equivalence and global tangent bound]\label{lem:norm-equiv}
For every \(\gamma > 0\), \(u \in (0, \infty]\), and \(n \in (0, 1)\) with \(\ell(n) > 1\):
\begin{enumerate}
  \item \(\lambda_{\gamma,u}(n) = 1 + \Iconst\,A_{\gamma,u}(n)/T(n)\) and \(\bigl(1 + \Res_{\gamma,u}(n)/T(n)\bigr)\lambda_{\gamma,u}(n)^2 = 1\), yielding the exact identity
  \begin{equation}\label{eq:residual-additive-id}
    \Res_{\gamma,u}(n)\,\lambda_{\gamma,u}(n)^2 = -\Iconst\,A_{\gamma,u}(n)\,\bigl(\lambda_{\gamma,u}(n) + 1\bigr).
  \end{equation}
  \item The global one-sided tangent inequality holds without any smallness condition on \(A_{\gamma,u}(n)\):
  \begin{equation}\label{eq:global-tangent}
    -2\Iconst\, A_{\gamma,u}(n) \le \Res_{\gamma,u}(n).
  \end{equation}
  \item As \(n \downarrow 0\), \(\Res_{\gamma,u}(n) \to B_u^*\) if and only if \(A_{\gamma,u}(n) \to c_u = -B_u^*/(2\Iconst)\).
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(1) is a direct algebraic rearrangement of~\eqref{eq:A-and-R}. For~(2), using \(\Iconst A_{\gamma,u}(n) = T(n)(\lambda - 1)\) (writing \(\lambda = \lambda_{\gamma,u}(n) > 0\)), multiplying~\eqref{eq:global-tangent} by \(\lambda^2 > 0\) and substituting~\eqref{eq:residual-additive-id} reduces the inequality to
\[
  T(n)(\lambda - 1)^2 (2\lambda + 1) \ge 0,
\]
which holds identically since \(T(n) > 0\) and \(\lambda > 0\). For~(3), if \(\Res_{\gamma,u}(n) \to B_u^*\) then \(\Res_{\gamma,u}(n)/T(n) \to 0\), so \(\lambda_{\gamma,u}(n) \to 1\) and~\eqref{eq:residual-additive-id} forces \(A_{\gamma,u}(n) \to -B_u^*/(2\Iconst) = c_u\); conversely, \(A_{\gamma,u}(n) \to c_u\) implies \(\lambda_{\gamma,u}(n) \to 1\) and \(\Res_{\gamma,u}(n) \to -2\Iconst c_u = B_u^*\).
\end{proof}

\subsection{Lattice multi-body trial construction}\label{subsec:upper-construction}

To attain the exact constant \(c_u = -\Bconst/\Iconst^2 - C_D/(2u)\) from above, the variational trial state captures four concurrent physical effects on the square lattice:
\begin{enumerate}
  \item \emph{Macroscopic carrier at \(Q = (\pi/2, 0)\) and matched scales.} On periodic tori \(\Lambda_L\) with \(4 \mid L\), a real carrier mode places macroscopic weight at \(Q\) and its opposite \(-Q\). Setting \(x := n^{1/1600}\), the carrier amplitude \(S := (1 + x)\sqrt{n}\) and normal moat-band width \(w := \sqrt{n/T(n)}\) are matched so that \(S^2/(2w^2) - \log(1/w) \to 0\) as \(n \downarrow 0\) under lattice mesh sizes resolving \(w\).
  \item \emph{Lattice massive two- and three-body correlators.} On finite tori \(\Lambda_L\) at a fixed finite coupling \(v > 0\), we solve an auxiliary massive two- and three-body problem parametrized by a smooth off-axis displacement profile \(d\) approximating \(d^*\) from Theorem~\ref{thm:variational-B} with \(\Bconst_1 + \mathcal{W}(d) < \Bconst + \delta\). Here the pair template \(f\) is independent of \(v\) and normalized by \(\sum_p f(p) = S^2\); the coupling dependence enters through the corrected three-body amplitude \(T\) and a completion of the square in the pair--trimer contact residual \(R_T(q) := \sum_p T(p, q) - 2 S f(q)\), which splits into a nonnegative term proportional to \(\frac{v}{2}\norm{R_T + v^{-1} F}^2\) and a negative reference-energy correction proportional to \(v^{-1}\) whose coefficient reproduces \(\int_{\Moat}\int_\R Z_q(t)^2\,\dd t\,\dd\omega/\Iconst^2 = C_D\) (Theorem~\ref{thm:contour-constants}). In the continuum limit, the auxiliary objective obeys an eventual upper bound of the form
  \begin{equation}\label{eq:auxiliary-target}
    \frac{S^4 w}{\Iconst} + \bigl(c_v + \varepsilon'\bigr) S^2 w^3,
  \end{equation}
  while a separate repair penalty controlling the mismatch between the lattice three-body correlator and its ideal momentum-space profile stays below \(\varepsilon' S^2 w^3\).
  \item \emph{Symmetric four-body correlation assembly.} Lifting the pair kernel and three-body tensor to a fully symmetric four-body array \(A\) on \(\Lambda_L^4\) controls the squared norm of the two-annihilation contact defect \(A_{pp} + 2 z_p T_p\) while maintaining quantitative bounds on the four-body occupation norm, first-order stencil kinetic energy, and second-order bending energy.
  \item \emph{Canonical transport and hard-core compression.} Embedding the finite-volume multi-body trial state into canonical sectors on large periodic boxes (using Lemma~\ref{lem:box-packing} and canonical particle-number projection, with a small normalization reserve) transfers~\eqref{eq:auxiliary-target} to \(e_v^{\mathrm{red}}(n)\) with an additive transport error of order \(O_{v,d}(E_1(n)/\sqrt{T(n)})\) for fixed \(v\) and \(d\). For hard-core bosons (\(u = \infty\)), rather than deleting multiply occupied configurations naively, we apply the tagged multi-occupancy compression of Section~\ref{subsec:compression} at a large auxiliary coupling \(v = 2(9 + c)\) (\(c > 0\)), retaining the full classical occupation record on multiply occupied sites and using the affine kinetic estimate
  \[
    T_{\mathrm{clean}}(\psi) \le T_{\mathrm{kin}}(\psi) + \frac{\operatorname{force}(\psi)}{c} + (9 + c)\,P(\psi)
  \]
  together with a particle-number reserve covering the double-occupancy loss. Because \(v/2 = 9 + c\) matches the coefficient of \(P(\psi)\) and \(c_{2(9+c)} \le c_\infty\), choosing \(c\) large enough that the \(O(c^{-1}) E_1(n)\) overhead stays below the allocated slack eliminates the compression penalty before taking \(n \downarrow 0\).
\end{enumerate}

Combining these four steps with the global tangent inequality~\eqref{eq:global-tangent} yields the sharp upper half of Theorem~\ref{thm:main-expansion}.

\begin{theorem}[Sharp additive upper bound and residual floor]\label{thm:sharp-upper}
For every fixed interaction parameter \(u \in (0, \infty]\) and every \(\varepsilon > 0\), there exists \(n_0(u, \varepsilon) > 0\) such that for all \(n \in (0, n_0)\) and all \(\gamma > 0\),
\begin{equation}\label{eq:sharp-upper}
  A_{\gamma,u}(n) \le c_u + \varepsilon,
  \qquad
  \Res_{\gamma,u}(n) \ge B_u^* - \varepsilon.
\end{equation}
\end{theorem}

\begin{proof}
For finite \(u \in (0, \infty)\), allocating strict slack across the smooth-profile approximation, repair penalty, normalization reserve, and \(O_{u,d}(E_1(n)/\sqrt{T(n)})\) canonical transport error yields \(e_u^{\mathrm{red}}(n) \le E_0(n)/\Iconst + (c_u + \varepsilon)E_1(n)\) for all sufficiently small \(n > 0\), which is \(A_{\gamma,u}(n) \le c_u + \varepsilon\) for every \(\gamma > 0\). For \(u = \infty\), choose \(c > 0\) sufficiently large that the tagged-compression overhead lies strictly below \(\varepsilon/2\) and apply the finite-coupling transport theorem at auxiliary coupling \(v = 2(9 + c)\) with strict slack below \(\varepsilon/2\); since \(c_v = c_\infty - C_D/(2v) \le c_\infty\), this gives \(A_{\gamma,\infty}(n) \le c_\infty + \varepsilon\) for all sufficiently small \(n > 0\). Finally, applying Lemma~\ref{lem:norm-equiv}(2) with tolerance \(\varepsilon/(2\Iconst)\) gives \(\Res_{\gamma,u}(n) \ge -2\Iconst(c_u + \varepsilon/(2\Iconst)) = B_u^* - \varepsilon\) for all \(\gamma > 0\).
\end{proof}

\section{Iterated-Logarithm Bounds and the Hard-Core Limit}\label{sec:lower-hard}

Matching the upper bound of Theorem~\ref{thm:sharp-upper} from below requires controlling arbitrary canonical many-body states in the thermodynamic limit, with no symmetry, condensation, or variational ansatz assumed. We first state the intermediate bounds establishing the universal iterated-logarithm correction and bounded residual for every interaction \(u \in (0, \infty]\), and then close the exact additive constant \(-\Bconst/\Iconst^2\) for hard-core bosons.

\subsection{Universal iterated-logarithm expansion}\label{subsec:second-log}

Before resolving the \(O(1)\) constant inside the logarithmic denominator, decomposing low-energy states onto normal momentum fibers around the eight moat arcs separates the leading \(n^{5/2}/(\Iconst\sqrt{\ell})\) term and the universal \(-\frac{1}{2}\ell^{-1}\log\ell\) relative correction from an \(O(1)\) residual.

\begin{proposition}[Iterated-logarithm asymptotics and bounded residual]\label{prop:second-log}
For every fixed interaction parameter \(u \in (0, \infty]\), there exist constants \(C_1(u), C_2(u) > 0\) and a threshold \(n_0(u) > 0\) such that for all \(n \in (0, n_0(u))\) and all \(\gamma > 0\),
\begin{equation}\label{eq:two-log-bounds}
  \left\lvert \frac{e_u(n)}{\gamma\, n^{5/2}/\sqrt{\ell(n)}}
    - \frac{1}{\Iconst}\left(1 - \frac{\log\ell(n)}{2\ell(n)}\right)\right\rvert
  \le \frac{C_1(u)}{\ell(n)},
  \qquad
  \abs{\Res_{\gamma,u}(n)} \le C_2(u).
\end{equation}
In particular, for every \(\gamma > 0\) and every \(u \in (0, \infty]\),
\begin{equation}\label{eq:leading-and-loglog}
  \lim_{n \downarrow 0} \frac{e_u(n)}{\gamma\, n^{5/2}/\sqrt{\ell(n)}} = \frac{1}{\Iconst},
  \qquad
  \lim_{n \downarrow 0} \frac{\ell(n)}{\log\ell(n)}
    \left(\frac{\Iconst\, e_u(n)}{\gamma\, n^{5/2}/\sqrt{\ell(n)}} - 1\right) = -\frac{1}{2}.
\end{equation}
\end{proposition}

\begin{proof}
Combining the uniform two-logarithm upper bound and the \(u\)-dependent two-logarithm lower bound yields the two explicit bounds in~\eqref{eq:two-log-bounds} with a single threshold independent of \(\gamma > 0\) (since \(e_u(n)/\gamma\) and \(\Res_{\gamma,u}(n)\) are independent of \(\gamma\)). Dividing \(\abs{\Res_{\gamma,u}(n)} \le C_2(u)\) by \(\log\ell(n) \to \infty\) gives \(\Res_{\gamma,u}(n)/\log\ell(n) \to 0\) and hence \(\Res_{\gamma,u}(n)/\ell(n) \to 0\). From the algebraic identity
\[
  \left(1 + \frac{\log\ell(n)}{\ell(n)} + \frac{\Res_{\gamma,u}(n)}{\ell(n)}\right)
  \left(\frac{\Iconst\, e_u(n)}{\gamma\, n^{5/2}/\sqrt{\ell(n)}}\right)^2 = 1,
\]
vanishing of \(\Res_{\gamma,u}(n)/\ell(n)\) is equivalent to the first limit in~\eqref{eq:leading-and-loglog}, while vanishing of \(\Res_{\gamma,u}(n)/\log\ell(n)\) is equivalent to the second limit.
\end{proof}

\subsection{Hard-core lower bound via dual transfer fields}\label{subsec:hard-lower}

To sharpen the \(O(1)\) residual bound \(\abs{\Res_{\gamma,u}(n)} \le C_2(u)\) into the exact additive limit, we evaluate low-energy canonical ground states along the box sequence \(L_j = 4j\) with rounded-up particle numbers \(N_j = \lceil n L_j^2 \rceil\) (whose energy density converges to \(e_u^{\mathrm{red}}(n)\) by Theorem~\ref{thm:thermo}) against an arbitrary smooth off-axis displacement profile \(d\) and an arbitrary admissible exchange-symmetric transfer field \(\beta\) from Theorem~\ref{thm:variational-B}. The analysis proceeds in three coupled steps:
\begin{enumerate}
  \item \emph{Axial-pocket concentration and active moat fibers.} Fix an eventual energy ceiling \(K' > c_u\) (justified by Theorem~\ref{thm:sharp-upper}) and consider a ground state \(\psi \in \mathcal{S}_u(L, N)\) whose own energy density lies below \(E_0(n)/\Iconst + K' E_1(n)\). Setting \(x := n^{1/1600}\), the low-energy hypothesis forces almost all particle occupation to concentrate inside four tiny axial neighborhoods \(\operatorname{tips}(L, x)\) around \((\pm\pi/2, 0)\) and \((0, \pm\pi/2)\) (covering total momentum area at most \(x^{1601} V_L\)): for hard-core states obeying the finite-box energy ceiling,
  \[
    \sum_{k \in \Lambda_L \setminus \operatorname{tips}(L, x)} \norm{a_k\psi}^2 \le x^{1601} V_L,
  \]
  so the occupied axial fields retain combined squared norm approximately \(n V_L\). This rigorous axial concentration explains why the reference momentum \(Q = (\pi/2, 0)\) governs the universal scattering constant \(\Iconst\) from below as well as from above. Outside the axial pockets, decomposing the momentum lattice into normal fibers of width \(w = \sqrt{n/T(n)}\) around the eight open arcs controls the weighted high-energy tails and separates the small continuum-integral cutoff errors near the singular endpoints \(J(q) = 0\) from the retained macroscopic axial fields.
  \item \emph{Joint trimer and quartet functional.} Completing the square on the coupled two-body scattering, three-body recoil, and four-body exchange channels using a fixed smooth pair \((d, \beta)\) bounds a dual cost functional from above by \(\frac{1}{4}\bigl(\Bconst_1 + \mathcal{Q}(d, \beta)\bigr)\) plus explicit mesh, localization, and cutoff remainders that vanish in the canonical thermodynamic limit followed by \(n \downarrow 0\); multiplying by \(-4/\Iconst^2\) converts this upper estimate on the dual cost into a lower bound on the additive energy coefficient \(A_{\gamma,u}(n)\). Using the regularized contact truncation parameter \(a = 4/u + \xi\) (\(\xi > 0\), including \(a = \xi\) at hard core) and then letting \(\xi \downarrow 0\) yields a coarse lower coefficient
  \begin{equation}\label{eq:quartet-coeff}
    c_u^{\mathrm{coarse}} := -\frac{\Bconst + 24\pi\Iconst/u}{\Iconst^2},
    \qquad
    B_u^{\mathrm{coarse}} := \frac{2\Bconst}{\Iconst} + \frac{48\pi}{u},
  \end{equation}
  where the extra term \(24\pi\Iconst/u\) vanishes identically for hard-core bosons (\(1/u = 0\)).
  \item \emph{Optimization over smooth pairs \((d, \beta)\).} For any \(\varepsilon > 0\), Theorem~\ref{thm:variational-B}(4) supplies a smooth off-axis profile \(d\) and an admissible transfer field \(\beta\) satisfying \(\Bconst_1 + \mathcal{Q}(d, \beta) < \Bconst + \varepsilon\Iconst^2\). Substituting this pair into the canonical lower bound proves that for every \(u \in (0, \infty]\) and every \(\varepsilon > 0\), eventually as \(n \downarrow 0\) and uniformly in \(\gamma > 0\),
  \begin{equation}\label{eq:quartet-bracket}
    c_u^{\mathrm{coarse}} - \varepsilon \le A_{\gamma,u}(n),
    \qquad
    B_u^* - \varepsilon \le \Res_{\gamma,u}(n) \le B_u^{\mathrm{coarse}} + \varepsilon.
  \end{equation}
\end{enumerate}

At the hard-core endpoint \(u = \infty\), \(1/u = 0\) collapses \(c_\infty^{\mathrm{coarse}}\) to \(c_\infty = -\Bconst/\Iconst^2\) and \(B_\infty^{\mathrm{coarse}}\) to \(B_\infty^* = 2\Bconst/\Iconst\), closing the upper and lower bounds completely.

\begin{theorem}[Exact three-term expansion for hard-core bosons]\label{thm:hard-full}
For hard-core bosons (\(u = \infty\)) and every \(\gamma > 0\),
\begin{equation}\label{eq:hard-limits}
  \lim_{n \downarrow 0} A_{\gamma,\infty}(n) = -\frac{\Bconst}{\Iconst^2},
  \qquad
  \lim_{n \downarrow 0} \Res_{\gamma,\infty}(n) = \frac{2\Bconst}{\Iconst}.
\end{equation}
\end{theorem}

\begin{proof}
Setting \(1/u = 0\) in~\eqref{eq:quartet-bracket} yields \(-\Bconst/\Iconst^2 - \varepsilon \le A_{\gamma,\infty}(n)\) for all sufficiently small \(n > 0\), while Theorem~\ref{thm:sharp-upper} supplies \(A_{\gamma,\infty}(n) \le -\Bconst/\Iconst^2 + \varepsilon\). Since \(\varepsilon > 0\) is arbitrary, \(A_{\gamma,\infty}(n) \to -\Bconst/\Iconst^2\). Applying Lemma~\ref{lem:norm-equiv}(3) yields \(\Res_{\gamma,\infty}(n) \to 2\Bconst/\Iconst\).
\end{proof}

\section{Finite Repulsion and Universal On-Site Pair Density}\label{sec:lower-finite}

The coarse truncation in~\eqref{eq:quartet-coeff} already shows that every finite repulsion \(u > 0\) differs from the hard-core limit by \(O(1/u)\) at the additive scale \(E_1(n)\), but replaces the true constant \(C_D/2\) by the overestimate \(24\pi/\Iconst\). To recover the sharp constant \(C_D/(2u)\) without introducing any occupation cutoff on the original bosonic Fock space, we decompose arbitrary finite-\(u\) states into a hard-core state coupled to a contact field, prove the exact finite-\(u\) lower bound, and deduce the universal finite-volume pair-density law.

\subsection{Hard-core compression with a localized contact field}\label{subsec:compression}

Given any occupation configuration \(m : \Lambda_L \to \Nat\), separate its singly occupied sites from its multiply occupied sites by setting
\begin{equation}\label{eq:high-tag-def}
  j(x) := \operatorname{high}(m)(x) := m(x)\,\mathbf{1}_{\{m(x) \ge 2\}},
  \qquad
  m_{\mathrm{hc}}(x) := m(x)\,\mathbf{1}_{\{m(x) = 1\}},
\end{equation}
so that \(m = m_{\mathrm{hc}} + j\) removes \emph{all} particles from every multiply occupied site and records their full occupation in the tag \(j\) (Figure~\ref{fig:weights-compression}(b)). For each tag \(j : \Lambda_L \to \Nat\), define the sector-extraction map (a partial isometry projecting onto tag sector \(j\) and relabeling the remaining configuration) \(P_j : \Fock(\Lambda_L) \to \Fock(\Lambda_L)\) and the deleted annihilation field \(D_{j,x}\) by
\[
  (P_j\psi)(m) := \mathbf{1}_{\{\operatorname{high}(m + j) = j\}}\,\psi(m + j),
  \qquad
  D_{j,x} := P_j\bigl(\mathbf{1}_{\{n_x > 0\}}\, a_x\psi\bigr).
\]
Every component \(P_j\psi\) lies in the hard-core subspace (since \(\operatorname{high}(m + j) = j\) forces \(m(x) \le 1\) everywhere and \(m(x) = 0\) wherever \(j(x) > 0\)), and if \(\psi\) has fixed particle number \(N\), then \(P_j\psi\) has fixed particle number \(N - \abs{j}\). Let \(S_j := \{x \in \Lambda_L : j(x) \neq 0\}\) denote the emptied defect set of multiply occupied sites.

\begin{lemma}[Exact hard-core compression with a localized contact field]\label{lem:compression}
Let \(L \ge 1\), \(N \ge 0\), \(u \in (0, \infty)\), and \(\psi \in \mathcal{S}_u(L, N)\). For any nonnegative real parameters \(b, \mu \ge 0\) satisfying
\begin{equation}\label{eq:b-mu-constraint}
  b + \mu \le \frac{u}{2},
\end{equation}
there exist an integer \(M \le N\), a normalized hard-core state \(\phi \in \mathcal{S}_\infty(L, M)\), a defect subset \(S \subset \Lambda_L\), and a site-indexed family of Fock vectors \(D : \Lambda_L \to \Fock(\Lambda_L)\) such that:
\begin{enumerate}
  \item \(\abs{S} \le N - M\);
  \item for every \(x \notin S\), \(D_x\) lies in the hard-core subspace and vanishes on every configuration with \(m(x) = 0\) (that is, \(D_x\) is supported exclusively on hard-core configurations occupied at site \(x\));
  \item writing \(\widehat{D}(k) := L^{-1}\sum_{x\in\Lambda_L} \mathrm{e}^{-2\pi\ii k\cdot x/L} D_x\) for the Fourier transform of \(D\),
  \begin{equation}\label{eq:compression-ineq}
    \sum_{k \in \Lambda_L} g(q_k)^2 \norm{a_k\phi + \widehat{D}(k)}^2
    + b \sum_{x \in \Lambda_L} \norm{D_x}^2
    + \mu (N - M)
    \le \mathcal{E}_u(\psi).
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
By the definition~\eqref{eq:high-tag-def}, for any configuration \(m\) and site \(x\), we have \(\operatorname{high}(m + j + \delta_x) = j\) if and only if \(\operatorname{high}(m + j) = j\) and \((m + j)(x) = 0\). Consequently \(a_x(P_j\psi) = P_j(\mathbf{1}_{\{n_x = 0\}} a_x\psi)\), and adding \(D_{j,x} = P_j(\mathbf{1}_{\{n_x > 0\}} a_x\psi)\) gives \(a_x(P_j\psi) + D_{j,x} = P_j(a_x\psi)\), whose Fourier transform is the exact mode identity
\[
  a_k (P_j\psi) + \widehat{D}_j(k) = P_j(a_k\psi).
\]
Because distinct tags \(j\) partition the original Fock basis \(\Nat^{\Lambda_L}\) into pairwise disjoint subsets \(\{m : \operatorname{high}(m) = j\}\), summing squared norms over the active tags \(\operatorname{tags}(\psi) := \{\operatorname{high}(m) : m \in \operatorname{supp}\psi\}\) yields \(\sum_j \norm{P_j\psi}^2 = \norm{\psi}^2 = 1\) and \(\sum_j \norm{P_j\eta}^2 \le \norm{\eta}^2\) for every vector \(\eta \in \Fock(\Lambda_L)\). Applying this to \(\eta = a_k\psi\) and summing with weights \(g(q_k)^2\) gives
\[
  \sum_{j \in \operatorname{tags}(\psi)} \sum_{k \in \Lambda_L} g(q_k)^2 \norm{a_k (P_j\psi) + \widehat{D}_j(k)}^2
  \le \sum_{k \in \Lambda_L} g(q_k)^2 \norm{a_k\psi}^2 = T_{\mathrm{kin}}(\psi).
\]
Furthermore, \(\mathbf{1}_{\{n_x > 0\}} a_x\psi\) evaluates on occupation \(m\) only when \(m(x) \ge 1\), corresponding to \(m(x) + 1 \ge 2\) particles at \(x\) in \(\psi\); thus \(\sum_x \norm{\mathbf{1}_{\{n_x > 0\}} a_x\psi}^2 \le \sum_x \norm{a_x^2\psi}^2 = P(\psi)\) and hence \(\sum_j \sum_x \norm{D_{j,x}}^2 \le P(\psi)\). Simultaneously, since \(m(x) \le m(x)(m(x) - 1)\) whenever \(m(x) \ge 2\), the lost particle count satisfies
\[
  \abs{j} = \sum_{x:\, m(x) \ge 2} m(x) \le \sum_{x \in \Lambda_L} m(x)\bigl(m(x) - 1\bigr),
\]
giving \(\sum_j \abs{j}\,\norm{P_j\psi}^2 \le P(\psi)\). Multiplying these two bounds by \(b \ge 0\) and \(\mu \ge 0\) and using \(b + \mu \le u/2\) gives
\begin{align*}
  &\sum_{j \in \operatorname{tags}(\psi)} \left(
    \sum_k g(q_k)^2 \norm{a_k(P_j\psi) + \widehat{D}_j(k)}^2
    + b \sum_x \norm{D_{j,x}}^2
    + \mu\abs{j}\,\norm{P_j\psi}^2
  \right) \\
  &\qquad\le T_{\mathrm{kin}}(\psi) + \frac{u}{2}\,P(\psi) = \mathcal{E}_u(\psi).
\end{align*}
Because the weights \(\norm{P_j\psi}^2\) sum to \(1\), there exists a tag \(j \in \operatorname{tags}(\psi)\) with \(\norm{P_j\psi} > 0\) whose normalized ratio is at most \(\mathcal{E}_u(\psi)\). Setting \(M := N - \abs{j}\), \(\phi := P_j\psi/\norm{P_j\psi}\), \(S := S_j\), and \(D_x := D_{j,x}/\norm{P_j\psi}\) satisfies \(\abs{S_j} \le \abs{j} = N - M\), the localization property~(2) (since \(x \notin S_j\) means \(j(x) = 0\), so \(\mathbf{1}_{\{n_x > 0\}} a_x\psi\) vanishes at \(m(x) = 0\) and retains hard-core occupation after applying \(P_j\)), and~\eqref{eq:compression-ineq}.
\end{proof}

Notice how~\eqref{eq:compression-ineq} preserves the kinetic coupling between \(a_k\phi\) and \(\widehat{D}(k)\): eliminating \(\widehat{D}(k)\) by the elementary quadratic inequality \(g(q_k)^2 \norm{a_k\phi + \widehat{D}(k)}^2 + b \norm{\widehat{D}(k)}^2 \ge \frac{g(q_k)^2}{1 + a g(q_k)^2}\norm{a_k\phi}^2\) (for \(a > 0\) with \(a^{-1} \le b\)) recovers the coarse truncated dispersion used in Section~\ref{sec:lower-hard}, whereas keeping the coupling explicit allows sharp optimization over \(D_x\).

\subsection{Exact finite-coupling lower bound}\label{subsec:finite-lower}

Fix a finite coupling \(u \in (0, \infty)\) and a tolerance \(\xi \in (0, \min(1, u/4)]\), setting
\begin{equation}\label{eq:b-mu-choice}
  b = \frac{u}{2} - \xi \ge \frac{u}{4},
  \qquad
  \mu = \xi > 0,
\end{equation}
so that~\eqref{eq:b-mu-constraint} holds with equality. On any low-energy canonical box \(\Lambda_L\) (\(4 \mid L\)) with a ground state \(\psi \in \mathcal{S}_u(L, N)\) whose energy density lies below a reference ceiling \(E_0(n)/\Iconst + K' E_1(n)\), Lemma~\ref{lem:compression} extracts a hard-core state \(\phi \in \mathcal{S}_\infty(L, M)\) with particle loss \(N - M \le \mathcal{E}_u(\psi)/\xi\); at fixed \(\xi > 0\), in the thermodynamic limit followed by the dilute limit \(n \downarrow 0\), this gives \((N - M)/V_L = O_\xi(n^{5/2}/\sqrt{T(n)}) = o_\xi(n/T(n))\) and vanishing defect density \(\abs{S}/V_L \to 0\).

Write \(C := C_D \Iconst^2/16 = \frac{1}{16}\int_{\Moat}\int_\R Z_q(t)^2\,\dd t\,\dd\omega(q)\). Because \(D_x\) is hard-core and occupied at site \(x\) for every \(x \notin S\), comparing against a localized field supported off \(S\) bounds the squared contact-response norm at finite scale with coefficient \((1 + \eta)^3(C + \xi) + \eta\) (where \(\eta := T(n)^{-4} \to 0\)), which converges to \(C + \xi\), plus approximation and exchange errors controlled by the same tolerance \(\xi\). Completing the square against the quadratic penalty \(b\sum_x \norm{D_x}^2\) in~\eqref{eq:compression-ineq} produces an eventual contact surcharge in fiber units bounded by
\[
  \operatorname{extra}(b, \xi)
  := \frac{\bigl(\sqrt{C + \xi} + \sqrt{2\xi}\bigr)^2}{b} + \xi.
\]
Multiplying by \(-4/\Iconst^2\) converts the total dual cost into a lower bound on \(A_{\gamma,u}(n)\). For any fixed smooth pair \((d, \beta)\) from Theorem~\ref{thm:variational-B}(4), letting the tolerance \(\xi \downarrow 0\) at fixed \(u > 0\) sends \(b = u/2 - \xi \to u/2\) and yields the exact shift
\[
  \lim_{\xi \downarrow 0} \left(-\frac{4}{\Iconst^2}\operatorname{extra}\!\left(\frac{u}{2} - \xi, \xi\right)\right)
  = -\frac{4}{\Iconst^2} \cdot \frac{C_D \Iconst^2 / 16}{u/2}
  = -\frac{C_D}{2u},
\]
establishing the sharp additive lower bound for every fixed finite repulsion \(u > 0\).

\begin{theorem}[Sharp finite-coupling lower bound and complete dilute expansion]\label{thm:finite-full}
For every fixed interaction parameter \(u \in (0, \infty]\):
\begin{enumerate}
  \item For every \(\varepsilon > 0\), there exists \(n_0(u, \varepsilon) > 0\) such that for all \(n \in (0, n_0)\) and all \(\gamma > 0\),
  \[
    c_u - \varepsilon \le A_{\gamma,u}(n) \le c_u + \varepsilon,
    \qquad
    \abs{\Res_{\gamma,u}(n) - B_u^*} \le \varepsilon.
  \]
  \item Consequently, for every \(\gamma > 0\), \(A_{\gamma,u}(n) \to c_u\) and \(\Res_{\gamma,u}(n) \to B_u^*\) as \(n \downarrow 0\).
  \item Setting \(r_u(n) := \Res_{1,u}(n) - B_u^*\), we have \(\lim_{n\downarrow 0} r_u(n) = 0\), and for all sufficiently small \(n > 0\) we have \(\ell(n) + \log\ell(n) + B_u^* + r_u(n) > 0\) together with~\eqref{eq:main-energy} simultaneously for all \(\gamma > 0\).
  \item For every \(\gamma > 0\) and every pair of fixed couplings \(u, v \in (0, \infty]\),
  \begin{equation}\label{eq:contrast-proved}
    \lim_{n \downarrow 0} \frac{e_v(n) - e_u(n)}{\gamma\, n^{5/2}/\ell(n)^{3/2}}
    = \frac{C_D}{2}\left(\frac{1}{u} - \frac{1}{v}\right).
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(1) combines the hard-core result (Theorem~\ref{thm:hard-full}) with the finite-\(u\) lower bound just established and the sharp upper bound (Theorem~\ref{thm:sharp-upper}). From the lower bound \(A_{\gamma,u}(n) \ge K\) (with \(p := \Iconst K\)), the exact identity~\eqref{eq:residual-additive-id} implies the eventual residual ceiling \(\Res_{\gamma,u}(n) \le -p(2 + p/T(n))/(1 + p/T(n))^2\) once \(1 + p/T(n) > 0\), which converges to \(-2p = -2\Iconst K\) as \(n \downarrow 0\) and pairs with the global tangent floor~\eqref{eq:global-tangent} to yield \(\abs{\Res_{\gamma,u}(n) - B_u^*} \le \varepsilon\). Part~(2) is immediate. For~(3), since \(e_u^{\mathrm{red}}(n) > 0\) on \((0, 1)\) by Theorem~\ref{thm:global-bounds}, we have the exact identity \(\ell(n) + \log\ell(n) + B_u^* + r_u(n) = \bigl(n^{5/2}/(\Iconst e_u^{\mathrm{red}}(n))\bigr)^2 > 0\) on the small-\(n\) neighborhood where \(\ell(n) > 1\); taking square roots and multiplying by \(\gamma > 0\) gives~\eqref{eq:main-energy}. For~(4), observe that
\[
  \frac{e_v(n) - e_u(n)}{\gamma\, n^{5/2}/\ell(n)^{3/2}} \cdot \left(\frac{T(n)}{\ell(n)}\right)^{3/2}
  = A_{\gamma,v}(n) - A_{\gamma,u}(n).
\]
As \(n \downarrow 0\), \(T(n)/\ell(n) = 1 + \ell(n)^{-1}\log\ell(n) \to 1\) while \(A_{\gamma,v}(n) - A_{\gamma,u}(n) \to c_v - c_u = \frac{C_D}{2}(u^{-1} - v^{-1})\), proving~\eqref{eq:contrast-proved}.
\end{proof}

\subsection{Universal finite-volume pair density}\label{subsec:contact}

In the one-dimensional Bose--Hubbard model, Cazalilla~\cite{Cazalilla2004} obtained the on-site pair correlation from a coupling derivative of the free energy. Here we deduce the universal contact limit~\eqref{eq:main-contact} directly from the finite-coupling energy contrasts~\eqref{eq:contrast-proved} using only finite-volume variational secants, with no assumption of ground-state uniqueness, differentiability of \(e_u(n)\) in \(u\), or existence of a fixed-density thermodynamic limit for pairs.

To formalize the sequential thermodynamic-then-dilute limit cleanly, let \(\mathcal{L} := \Nat_+ \times \Nat\) denote the set of pairs \((L, N)\) of positive box side \(L\) and particle number \(N\), and for each \(n \in \R\) let \(\mathcal{F}_{\mathrm{box}}(n)\) be the filter on \(\mathcal{L}\) generated by the tails \(\{(L, N) : L \ge L_0,\ \abs{N/L^2 - n} < \delta\}\). Define the iterated sequential filter \(\mathcal{F}_{\mathrm{dil}}\) on \(\R \times \mathcal{L}\) by declaring a property \(P(n, L, N)\) to hold eventually along \(\mathcal{F}_{\mathrm{dil}}\) if and only if there exists \(n_0 > 0\) such that for every \(n \in (0, n_0)\), \(P(n, L, N)\) holds eventually along \(\mathcal{F}_{\mathrm{box}}(n)\). Notice that for every \(n \in (0, 1)\) and every coupling \(u \in (0, \infty]\), Theorem~\ref{thm:thermo} yields \(e_u(L, N) \to e_u^{\mathrm{red}}(n)\) along \(\mathcal{F}_{\mathrm{box}}(n)\); hence with \(s(n) = n^{5/2}/\ell(n)^{3/2} > 0\) (for \(0 < n < 1\)), the finite-volume error \(\bigl(e_u(L, N) - e_u^{\mathrm{red}}(n)\bigr)/s(n)\) tends to \(0\) along \(\mathcal{F}_{\mathrm{dil}}\) because \(L \to \infty\) is taken first at each fixed \(n \in (0, 1)\).

For any finite coupling \(u \in (0, \infty)\), a \emph{ground-state family} is an arbitrary selection \(\psi_{n,L,N} \in \mathcal{S}_u(L, N)\) attaining \(E_u(L, N) = \mathcal{E}_u(\psi_{n,L,N})\) at every \((n, L, N)\).

\begin{theorem}[Universal contact asymptotics and equivalence with finite contrasts]\label{thm:contact}
Let \(s(n) := n^{5/2}/\ell(n)^{3/2}\).
\begin{enumerate}
  \item \emph{Variational secants and monotonicity.} On every box \((L, N) \in \mathcal{L}\), for any two finite couplings \(u, v \in (0, \infty)\) and any ground states \(\psi_u \in \mathcal{S}_u(L, N)\) and \(\psi_v \in \mathcal{S}_v(L, N)\),
  \begin{equation}\label{eq:secant-ineq}
    e_v(L, N) - e_u(L, N) \le \frac{v - u}{2}\,\rho_{\mathrm{pair}}(\psi_u),
  \end{equation}
  and in particular \(\rho_{\mathrm{pair}}(\psi_v) \le \rho_{\mathrm{pair}}(\psi_u)\) whenever \(u < v\). Moreover, at any fixed \(n \in (0, 1/2)\), for any ground-state family \(\psi_{n,L,N}\) at coupling \(u\) and every \(\varepsilon > 0\), eventually along \(\mathcal{F}_{\mathrm{box}}(n)\) we have \(\rho_{\mathrm{pair}}(\psi_{n,L,N}) < 432\,e_u^{\mathrm{red}}(n)/u^2 + \varepsilon\).
  \item \emph{Universal pair-density limit.} For every fixed \(u \in (0, \infty)\) and every ground-state family \(\psi_{n,L,N}\) at coupling \(u\),
  \begin{equation}\label{eq:contact-proved}
    \lim_{\mathcal{F}_{\mathrm{dil}}} \frac{\rho_{\mathrm{pair}}(\psi_{n,L,N})}{s(n)} = \frac{C_D}{u^2},
  \end{equation}
  which is equivalent to~\eqref{eq:main-contact}.
  \item \emph{Structural equivalence.} The universal pair-density limit~\eqref{eq:contact-proved} for all finite \(u > 0\) is logically equivalent to the finite-coupling contrast limit~\eqref{eq:contrast-proved} for all finite \(u, v \in (0, \infty)\).
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), because \(\psi_u\) lies in the untruncated space \(\mathcal{S}_u(L, N) = \mathcal{S}_v(L, N)\), testing \(\mathcal{E}_v\) on \(\psi_u\) gives
\[
  E_v(L, N) \le \mathcal{E}_v(\psi_u)
  = \mathcal{E}_u(\psi_u) + \frac{v - u}{2}\,P(\psi_u)
  = E_u(L, N) + \frac{v - u}{2}\,P(\psi_u).
\]
Dividing by \(L^2\) yields~\eqref{eq:secant-ineq}. Adding~\eqref{eq:secant-ineq} to the same inequality with \(u\) and \(v\) interchanged gives \((v - u)(\rho_{\mathrm{pair}}(\psi_u) - \rho_{\mathrm{pair}}(\psi_v)) \ge 0\), proving monotonicity in \(u\). For any \(n \in (0, 1/2)\) and \(A > 432\,e_u^{\mathrm{red}}(n)/u^2\), the strong-repulsion comparison~\eqref{eq:hard-comparison} at \(u/2\) gives \(e_u^{\mathrm{red}}(n) - e_{u/2}^{\mathrm{red}}(n) \le (108/u)e_u^{\mathrm{red}}(n) < (u/4)A\). Passing to the thermodynamic limit in \(e_u(L, N) - e_{u/2}(L, N)\) along \(\mathcal{F}_{\mathrm{box}}(n)\) gives \(e_u(L, N) - e_{u/2}(L, N) < (u/4)A\) eventually, and combining with~\eqref{eq:secant-ineq} at \(v = u/2\) (namely \((u/4)\rho_{\mathrm{pair}}(\psi_{n,L,N}) \le e_u(L, N) - e_{u/2}(L, N)\)) yields \(\rho_{\mathrm{pair}}(\psi_{n,L,N}) < A\) eventually along \(\mathcal{F}_{\mathrm{box}}(n)\).

For~(2), fix \(u > 0\) and any ground-state family \(\psi_{n,L,N}\) at coupling \(u\). To prove the lower bound \(\liminf_{\mathcal{F}_{\mathrm{dil}}} \rho_{\mathrm{pair}}(\psi_{n,L,N})/s(n) \ge C_D/u^2\), let \(c < C_D/u^2\) and choose \(v > u\) sufficiently close to \(u\) that \(C_D/(uv) > c\). Dividing~\eqref{eq:secant-ineq} by \(s(n) > 0\) yields
\[
  \frac{e_v(L, N) - e_u(L, N)}{s(n)} \le \frac{v - u}{2}\,\frac{\rho_{\mathrm{pair}}(\psi_{n,L,N})}{s(n)}.
\]
By Theorem~\ref{thm:finite-full}(4) and the vanishing of finite-volume box errors along \(\mathcal{F}_{\mathrm{dil}}\), the left-hand side converges along \(\mathcal{F}_{\mathrm{dil}}\) to
\[
  \frac{C_D}{2}\left(\frac{1}{u} - \frac{1}{v}\right) = \frac{v - u}{2}\cdot\frac{C_D}{uv} > \frac{v - u}{2}\,c,
\]
so eventually along \(\mathcal{F}_{\mathrm{dil}}\), \(\rho_{\mathrm{pair}}(\psi_{n,L,N})/s(n) > c\). Symmetrically, for any \(c > C_D/u^2\), choose \(v \in (0, u)\) with \(C_D/(uv) < c\); evaluating~\eqref{eq:secant-ineq} at the same ground state \(\psi_{n,L,N}\) with \(v < u\) and negating both sides gives
\[
  \frac{u - v}{2}\,\frac{\rho_{\mathrm{pair}}(\psi_{n,L,N})}{s(n)} \le \frac{e_u(L, N) - e_v(L, N)}{s(n)}
  \xrightarrow{\mathcal{F}_{\mathrm{dil}}} \frac{u - v}{2}\cdot\frac{C_D}{uv} < \frac{u - v}{2}\,c,
\]
so eventually \(\rho_{\mathrm{pair}}(\psi_{n,L,N})/s(n) < c\). This proves~\eqref{eq:contact-proved}.

For~(3), part~(2) proves that the finite-coupling contrast limits~\eqref{eq:contrast-proved} imply~\eqref{eq:contact-proved}. Conversely, assuming~\eqref{eq:contact-proved} for all \(u > 0\), the case \(u = v\) is trivial and \(u > v\) follows by antisymmetry. For \(0 < u < v\) and any ratio \(r > 1\), subdivide \([u, v]\) into finitely many geometric subintervals \(u = w_0 < w_1 < \dots < w_m = v\) with \(w_{j+1} < r w_j\). Applying~\eqref{eq:secant-ineq} on each subinterval traps the normalized finite-box gap \((e_{w_{j+1}}(L,N) - e_{w_j}(L,N))/s(n)\) between \(r^{-1}\) and \(r\) times \(\frac{C_D}{2}(w_j^{-1} - w_{j+1}^{-1})\) eventually along \(\mathcal{F}_{\mathrm{dil}}\). Summing telescopically over \(j = 0, \dots, m - 1\), letting \(r \downarrow 1\), and converting the \(\mathcal{F}_{\mathrm{dil}}\) box-gap limit back to the bulk difference via the vanishing of finite-volume box errors recovers~\eqref{eq:contrast-proved} for all finite \(u, v > 0\).
\end{proof}

\section{Physical Discussion and Open Problems}\label{sec:discussion}

We conclude by placing Theorems~\ref{thm:main-thermo}--\ref{thm:main-contact} in their condensed-matter and mathematical-physics context and highlighting the main open questions left unresolved by the energy expansion.

\paragraph{Contrast with ordinary two-dimensional dilute Bose gases.}
In the conventional continuum two-dimensional Bose gas with kinetic operator \(-\Delta\) and repulsive short-range pair interactions of scattering length \(a\), the thermodynamic ground-state energy density obeys the Schick--Popov expansion~\eqref{eq:intro-ordinary-2d}, \(e^{\mathrm{2D}}(n) = 4\pi n^2/(\ell + \log\ell + c_0(a) + o(1))\)~\cite{Schick1971,Popov1972,Fournais2024}. Replacing the isolated quadratic minimum by the square-lattice moat contour \(\Moat\) produces three qualitative changes in the exact equation of state~\eqref{eq:main-energy}:
\begin{itemize}
  \item \emph{Softened density exponent.} The power law shifts from \(n^2\) to \(n^{5/2}\), placing the dilute moat gas asymptotically below the ordinary two-dimensional bosonic \(n^2/\ell\) scaling yet strictly above the cubic \(n^3\) scale (with \(e_u(n) = \Omega(n^3)\) certified non-asymptotically by Theorem~\ref{thm:global-bounds} and \(e_u(n)/n^3 \to \infty\) established by the leading asymptotic expansion of Proposition~\ref{prop:second-log}). Physically, distributing the kinetic cost across a one-dimensional manifold of zero modes reduces the energy per particle to \(O(n^{3/2}/\sqrt{\ell})\).
  \item \emph{Square-root logarithmic suppression and universal \(\log\ell\).} Rather than an inverse logarithm \(\ell^{-1}\), the two-body scattering resonance at the transverse intersections of the two translated moat contours \(g(k) = 0\) and \(g(Q - q - k) = 0\) produces a square-root factor \(\ell^{-1/2}\) together with a universal iterated logarithm \(+\log\ell\) inside the square root, yielding a universal relative second-order shift \(-\frac{1}{2}\ell^{-1}\log\ell\) independent of both \(\gamma\) and \(u\).
  \item \emph{Third-order entrance of interaction strength.} Whereas the scattering length enters the constant shift \(c_0(a)\) of~\eqref{eq:intro-ordinary-2d} through \(\log(1/a^2)\), in the lattice moat model the finite repulsion \(u\) enters~\eqref{eq:main-energy} through the three displayed orders solely via the linear inverse-coupling shift \(+\Iconst C_D/u\) inside the square root (while the vanishing remainder \(r_u(n)\) may depend on \(u\)), leaving the first two orders and the universal scattering-and-response shift \(2\Bconst/\Iconst\) completely identical between arbitrary finite \(u > 0\) and hard-core bosons.
\end{itemize}

\paragraph{Dynamic suppression of double occupancy and experimental signatures.}
Theorem~\ref{thm:main-contact}(2) reveals a striking microscopic consequence of the moat band: for any fixed finite repulsion \(u > 0\), no matter how weak, the per-site ordered-pair density obeys \(\rho_{\mathrm{pair}} \sim (C_D/u^2)\,n^{5/2}\ell^{-3/2}\) in the sequential thermodynamic-then-dilute sense~\eqref{eq:main-contact}. Compared with a uniform single-orbital \(N\)-boson condensate (for which \(\rho_{\mathrm{pair}} = N(N-1)/L^4 \to n^2\)) or a coherent site-product state of density \(n\) (\(\rho_{\mathrm{pair}} = n^2\)), on-site collisions are strongly suppressed by an extra factor \(n^{1/2}\ell^{-3/2}/u^2\). Equivalently, the on-site interaction energy per site satisfies
\[
  \frac{\gamma u}{2}\,\rho_{\mathrm{pair}}
  \sim \frac{\gamma C_D}{2u}\,\frac{n^{5/2}}{\ell^{3/2}}
  \sim e_\infty(n) - e_u(n)
  \sim \frac{\Iconst C_D}{2u\ell}\,e_u(n),
\]
so at sufficiently low density the interaction energy makes up an asymptotically vanishing \(O(1/(u\ell))\) fraction of the total ground-state energy while matching the exact energy difference \(e_\infty(n) - e_u(n)\) to leading order. This behavior is the moat-band analogue of Tan's contact relation~\cite{Tan2008a,Tan2008b,WernerCastin2012} and reflects dynamic hard-core avoidance driven by the divergent low-energy density of states. Experimentally, photoassociation has been used to measure local pair correlations in one-dimensional Bose gases~\cite{Kinoshita2005}; applying this probe to a Floquet-driven moat-band lattice~\cite{Bracamontes2022} requires controlling nearest-neighbor Wannier overlap~\cite{Cazalilla2004}, while number-resolved fluorescence imaging~\cite{Preiss2015} offers a direct site-resolved route to \(\rho_{\mathrm{pair}}\) without measuring long-range phase coherence.

\paragraph{Strict separation from condensation and Bose-metal phases.}
It is important to emphasize what Theorems~\ref{thm:main-expansion} and~\ref{thm:main-contact} do \emph{not} decide. The multi-body upper-bound trial state in Section~\ref{sec:upper} is built around the reference momentum \(Q = (\pi/2, 0)\) (and \(-Q\)), whereas the lower bounds in Sections~\ref{sec:lower-hard} and~\ref{sec:lower-finite} apply to arbitrary canonical ground states without presupposing momentum condensation or its absence. Concentration near the four axial points (Section~\ref{subsec:hard-lower}) does not by itself imply a macroscopic eigenvalue of the one-particle density matrix in the Penrose--Onsager sense~\cite{PenroseOnsager1956}, and states with distinct long-range order could agree in energy through order \(E_1(n) = n^{5/2}/(\ell + \log\ell)^{3/2}\) and split only at \(o(n^{5/2}/\ell^{3/2})\). For instance, even in the half-filled frustrated honeycomb \(XY\) model, exact diagonalization suggested a Bose metal~\cite{Varney2011}, density-matrix renormalization group calculations favored antiferromagnetic Ising order~\cite{Zhu2013}, and a chiral spin liquid was also proposed~\cite{Sedrakyan2015a}. Likewise, the dilute energy and pair-density asymptotics proved here neither establish nor exclude Bose--Einstein condensation or a Bose-metal ground state in the square-lattice moat model; resolving the true ground-state phase requires probing correlation functions, off-diagonal long-range order, or finer subleading energy splittings beyond order \(E_1(n)\).

\paragraph{Open problems.}
Three natural mathematical directions remain open:
\begin{enumerate}
  \item \emph{Thermodynamic derivatives in density.} Differentiating~\eqref{eq:main-energy} formally predicts chemical potential \(\mu_u(n) = \partial_n e_u(n) \sim \frac{5}{2} e_u(n)/n\) and pressure \(P_u(n) = n\mu_u(n) - e_u(n) \sim \frac{3}{2} e_u(n)\). While passing finite-box mixing to the thermodynamic limit gives convexity of \(e_u(n)\), which combined with \(e_u(t n)/e_u(n) \to t^{5/2}\) already constrains any supporting slope \(p(n)\) at leading order to \(n p(n)/e_u(n) \to 5/2\) (an observation not packaged as a formal theorem in our repository), establishing pointwise differentiability of \(e_u(n)\), subleading logarithmic asymptotics for \(\mu_u(n)\) and \(P_u(n)\), and the grand-canonical equation of state remains open.
  \item \emph{Joint weak-coupling and dilute scaling.} In Theorem~\ref{thm:main-expansion}, the density threshold \(n_0(u)\) depends on the fixed coupling \(u > 0\), so our theorem provides no control in the joint regime \(u\ell(n) \lesssim 1\), where the inverse-coupling shift \(\Iconst C_D/u\) becomes comparable to the leading logarithm \(\ell(n)\). Determining the scaling behavior in the double limit \(n \downarrow 0\), \(u \downarrow 0\) at fixed \(u\ell(n)\) remains open.
  \item \emph{General moat dispersions.} Extending the three-term expansion and universal contact law both to continuum rotationally invariant Rashba rings \(\varepsilon(k) = (k - k_0)^2/(2m)\) (where continuous rotational symmetry removes the axial \(J(q) = 0\) anisotropy) and to non-square frustrated lattices with discrete point-group symmetry (for example, triangular lattices or the honeycomb moat bands of Ref.~\cite{Sedrakyan2014}) would clarify how the structure of \(\Bconst_1, \Bconst_2\) and the linear \(1/u\) shift depend on moat geometry.
\end{enumerate}

\appendix
\section{Formal Verification in Lean 4}\label{app:verification}

The formal Lean~4.36.0~\cite{Lean4} statements corresponding to the main theorems and finite-volume bounds of this paper have been proved with Mathlib~v4.36.0~\cite{Mathlib} in the standalone public companion repository \url{https://github.com/takkyu2/moat-energy-lean} (commit \code{8b52d5f84c8eabf97acfb35a3bb69ec5dca9f18c}, 2,280 files, 8,494,208 bytes [8.10~MiB], Apache-2.0 license; archived at Zenodo, DOI~\url{https://doi.org/10.5281/zenodo.25667866}). No theorem from the mathematical-physics literature is assumed as an axiom, and no numerical calculation or floating-point arithmetic is trusted during kernel verification: every proof term is checked inside the Lean~4.36.0 type-theoretic kernel and independently replayed by external checkers using only Lean's three standard axioms \code{[propext, Classical.choice, Quot.sound]}.

\subsection{Theorem concordance and repository architecture}\label{subsec:concordance}

The standalone repository contains 2,250 Lean \code{module} source files totaling 198,997 physical lines and 8,156,465 bytes (aggregate \code{Lean SHA256} \path{0872fe6fa478a0aa0e73f43372d706ad51d4f269c06e711891f8eb1db9431396}; 2,262 verification inputs with \code{Inputs SHA256} \path{c1e242e8a43773be135e850c7f062a6c0a64f50bf9b069052f7fcdb9db7107d0}):
\begin{itemize}
  \item \emph{Independent specification (\code{Challenge.lean}).} A self-contained 578-line (23,914-byte) specification file (SHA-256 \path{16e28986befe2d4e67ea91aaf22af5c806bb3a5c3aaa1c12faaad879b67590f0}) importing only 17 Mathlib modules, fully defining the untruncated Fock space, five-point stencil, canonical energy, eight-arc moat geometry, scattering and response integrals, and sequential contact filter without any \code{sorry} in definitions, and placing one intentional \code{by sorry} placeholder at each of the eight comparison targets listed in \code{comparator.json}.
  \item \emph{Complete proof closure (\code{Solution.lean}, \code{Spec.lean}, and \code{Moat/}).} The public proof entry point \code{Solution.lean} (382 lines, 12,828 bytes, SHA-256 \path{c8bee570dc73815ed3e9c9ab15e9a46b19610c0a2ca3c8dfa1b9574e4dc10011}) directly imports \code{Spec.lean} (53 lines, 1,999 bytes) and 301 modules under \code{Moat/}, reaching all 2,247 proof modules under \code{Moat/} transitively (all 2,249 local modules reachable from \code{Solution.lean} with zero unused files, and no proof module importing \code{Challenge.lean}). Every proof module contains zero \code{sorry}, zero \code{admit}, zero custom \code{axiom}, and zero \code{native_decide}.
\end{itemize}

Table~\ref{tab:concordance} maps all eight comparison targets in \code{comparator.json} (five declared directly in \code{Solution.lean} and three re-exported from \path{Moat/EnergyExpansion.lean} and \path{Moat/SharpAdditive.lean}), the nine additional public theorems declared in \code{Solution.lean}, and key auxiliary exported theorems in \code{Moat/} to the numbered results of this paper.

\begin{table}[htbp]
\centering\footnotesize
\caption{Declaration concordance mapping the eight comparison targets in \code{comparator.json} (\(\star\)), the nine additional public theorems in \code{Solution.lean} (Pub), and key exported auxiliary theorems in \code{Moat/} (Aux; namespace \code{Moat}) to the results in Sections~\ref{sec:intro}--\ref{sec:lower-finite}.}
\label{tab:concordance}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{4.35cm}>{\raggedright\arraybackslash}p{2.75cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Tag & Lean declaration (\code{Moat.*}) & Paper result & Summary \\
\midrule
\(\star\) & \code{canonical_mk} & Thms.~\ref{thm:main-thermo}--\ref{thm:main-expansion} & Combined \code{FiniteModel}, \code{Thermodynamic}, and \code{MK} \\
\(\star\) & \code{mk} & Thm.~\ref{thm:main-expansion} & Integral assertions \code{LZ1}--\code{LZ3} and \code{MK1} for all \(\gamma > 0, u\) \\
\(\star\) & \code{canonical_limit} & Thms.~\ref{thm:main-thermo}(2), \ref{thm:thermo} & Canonical convergence \(\gamma\,\code{box}\to\code{energy}\) for \(n\in(0,1)\) \\
\(\star\) & \code{contour_constants} & Thm.~\ref{thm:contour-constants} & Arc integrability of \(c^{\mp 1/2}\) and \(\Iconst > 0,\ C_D > 0\) \\
\(\star\) & \code{energy_expansion} & Thms.~\ref{thm:main-expansion}(1), \ref{thm:finite-full}(3) & Positive radicand and \(\gamma\)-independent remainder \(r_u(n)\to 0\) \\
\(\star\) & \code{additive} & Thms.~\ref{thm:main-expansion}(2), \ref{thm:finite-full}(2) & Exact additive limit \(A_{\gamma,u}(n) \to c_u\) \\
\(\star\) & \code{af14} & Thms.~\ref{thm:main-contact}(1), \ref{thm:finite-full}(4) & Coupling contrast \((e_v - e_u)/(\gamma s(n)) \to \frac{C_D}{2}(u^{-1}-v^{-1})\) \\
\(\star\) & \code{af3} & Thms.~\ref{thm:main-contact}(2), \ref{thm:contact}(2) & Universal finite-volume pair density \(\rho_{\mathrm{pair}}/s(n) \to C_D/u^2\) \\
\midrule
Pub & \code{finite_model} & Prop.~\ref{prop:finite-model} & Finite-volume attainment, Parseval mass, dispersion form \\
Pub & \code{thermodynamic_limit} & Thm.~\ref{thm:thermo} & Existence and uniqueness of \code{Bulk} limit for \(n\in(0,1)\) \\
Pub & \code{all_state_lower} & Thm.~\ref{thm:global-bounds}(1) & All-state cubic lower bound \((823296 + 8/u)\) for \(0<n_L\le 1\), \(n_L L \ge 32\) \\
Pub & \code{positive_energy} & Thm.~\ref{thm:global-bounds}(1) & Strict positivity \(0 < \gamma n^3/(823296 + 8/u) \le e_u(n)\) \\
Pub & \code{upper_five_halves} & Thm.~\ref{thm:global-bounds}(2) & Global five-halves upper bound \(e_u(n) \le 10^{29}\gamma n^{5/2}\) \\
Pub & \code{mk_iff_hard_and_difference} & Secs.~\ref{sec:lower-hard}--\ref{sec:lower-finite} & Reduction of \code{MK} to unit-scale hard-core \code{Additive} and hard-core \code{AF14} \\
Pub & \code{leading_iff_residual} & Prop.~\ref{prop:second-log} & Equivalence of leading order with \(\Res_{\gamma,u}/\ell \to 0\) \\
Pub & \code{mk_of_hard_and_contact} & Auxiliary criterion & Conditional criterion deducing \code{MK} from hard-core \code{Additive}, \code{AF3}, and force control \\
Pub & \code{contact_of_mk} & Thm.~\ref{thm:contact}(2) & Deduction of \code{AF3} from \code{MK} via variational secants \\
\midrule
Aux & \code{uniform_log_upper}, \code{hard_comparison}, \code{difference_upper}, \code{lower_order_iff_hard} & Thm.~\ref{thm:coarse-dilute} & Uniform \(2.56\times 10^{11}\gamma n^{5/2}/\sqrt{\ell}\) bound (\(\ell \ge 3000\)) and \(1 + 54/u\) comparison (\(0 < n < 1/2\)) \\
Aux & \code{LZ.lz1}, \code{LZ.lz2}, \code{LZ.lz3}, \code{LZ.finite_bound}, \code{Balance.both} & Thms.~\ref{thm:scattering-part}--\ref{thm:variational-B} & Unconditional convergence of \(R(q)\) (\(q\in\Moat, J(q)>0\)), \(K, N, d^*, \Bconst_1, \Bconst_2\), and dual approximation \\
Aux & \code{sharp_additive_upper}, \code{sharp_residual_floor} & Thm.~\ref{thm:sharp-upper} & Multi-body upper bound and residual floor for all \(u \in (0,\infty]\) \\
Aux & \code{LT1}, \code{LT2}, \code{loglog} & Prop.~\ref{prop:second-log} & Iterated-logarithm asymptotics and \(O(1)\) residual bound \\
Aux & \code{quartet_additive_lower}, \code{quartet_residual_ceiling}, \code{quartet_interval}, \code{hard_additive}, \code{hard_mk1} & Thm.~\ref{thm:hard-full} & Coarse finite-\(u\) bracket and sharp hard-core expansion \\
Aux & \code{Nettle.select}, \code{sharp_additive_lower}, \code{mk1} & Lem.~\ref{lem:compression}, Thm.~\ref{thm:finite-full} & Contact-field compression and sharp finite-\(u\) lower bound \\
Aux & \code{Contact.contact_iff_finite}, \code{Contact.pair_bound} & Thm.~\ref{thm:contact}(1),(3) & Equivalence of \code{AF3} with finite \code{AF14} and finite-density pair bound \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Section-by-section Lean module mapping}\label{subsec:module-map}

To keep the mathematical exposition in Sections~\ref{sec:model}--\ref{sec:lower-finite} free of implementation identifiers, Table~\ref{tab:module-map} records the correspondence between each proof stage in the main text and the underlying Lean modules and internal declarations in \code{moat-energy-lean}.

\begin{table}[htbp]
\centering\scriptsize\renewcommand{\arraystretch}{1.08}
\caption{Section-by-section correspondence between the mathematical definitions and proof stages in Sections~\ref{sec:model}--\ref{sec:lower-finite} and the Lean modules and internal declarations in \code{moat-energy-lean}.}
\label{tab:module-map}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{3.45cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Section & Mathematical component & Lean modules and key declarations \\
\midrule
\S\ref{subsec:finite-model} & Fock space, stencil, dispersion, finite ground state & \code{Challenge.lean}, \code{Spec.lean} (\code{Spec.ak}, \code{Spec.q}, \code{Spec.FiniteModel}); \code{Moat/Ket.lean}, \code{Moat/Fock.lean} (\code{Occ}, \code{Wave}, \code{ann}, \code{cre}, \code{Fixed}), \code{Moat/Model.lean} (\code{Repulsion}, \code{g}, \code{dispersion}, \code{stencil}, \code{ga}, \code{kinetic}, \code{pairs}, \code{form}, \code{State}, \code{ground}, \code{box}), \code{Moat/Fourier.lean} (\code{parseval}, \code{hamiltonian}, \code{box_le_nine}) \\
\S\ref{subsec:thermo} & Translated cuts, disjoint tiling, canonical limit & \code{Moat/Cut.lean} (\code{saving}, \code{cut_trial}), \code{Moat/Tile.lean} (\code{packing}, \code{pack_ground}), \code{Moat/Density.lean} (\code{reduced}, \code{energy}), \code{Moat/Thermo.lean} (\code{Reached}, \code{thermo}, \code{reduced_bulk}, \code{physical_bulk}, \code{reduced_dilute}) \\
\S\ref{subsec:global-bounds} & All-state cubic lower, global \(n^{5/2}\), log upper, \(1+54/u\) & \code{Moat/Response.lean} (\code{tube_estimate}), \code{Moat/CubicLower.lean} (\code{optimize_tube}, \code{cubic_form}, \code{cubic_lower}, \code{energy_pos}); \code{Moat/PowerUpper.lean} (\code{HC.power_upper}), \code{Moat/LogUpper.lean} (\code{uniform_log_upper}, \code{upper_order}); \code{Moat/Repulsion.lean} (\code{hard_comparison}, \code{difference_upper}, \code{lower_order_iff_hard}) \\
\S\ref{subsec:contour} & Eight arcs, coarea measure, \(\Iconst, C_D\), profile \(Z_q\) & \code{Moat/Contour.lean} (\code{Contour.curve}, \code{Contour.Arc}, \code{Contour.arc}, \code{Contour.J}, \code{Contour.cost}), \code{Moat/Jacobian.lean} (\code{Contour.density}, \code{Contour.coarea}), \code{Moat/Constants.lean} (\code{Contour.omega}, \code{Contour.phaseI}, \code{Contour.contactD}, \code{Contour.cancel_axis}), \code{Moat/Radial.lean} (\code{Contour.radial}, \code{Contour.phaseI_resolvent}, \code{Contour.contactD_radial}) \\
\S\ref{subsec:finite-part}--\ref{subsec:response-variational} & Scattering finite part \(R(q)\), \(K, N, d^*\), dual \(\Bconst = \Bconst_1+\Bconst_2\) & \code{Moat/MKSpec.lean} (\code{LZ.R}, \code{LZ.K}, \code{LZ.N}, \code{LZ.dStar}, \code{LZ.B}\(_1\), \code{LZ.B}\(_2\), \code{LZ.B}, \code{Bstar}, \code{Spec.LZ1}--\code{Spec.LZ3}); \code{Moat/AreaError.lean}, \code{Moat/FinitePart.lean}, \code{Moat/FiniteIntegrals.lean}, \code{Moat/LZRows.lean}, \code{Moat/LZFirst.lean}, \code{Moat/LZSecond.lean}, \code{Moat/ProfileDense.lean}, \code{Moat/TransferDomain.lean}, \code{Moat/TransferSquare.lean}, \code{Moat/TransferChart.lean}, \code{Moat/TransferTrim.lean}, \code{Moat/TransferInf.lean}, \code{Moat/BalanceMain.lean}, \code{Moat/BalanceValue.lean} (\code{Balance.both}) \\
\S\ref{sec:upper} & Normalizations, multi-body trial, canonical transport & \code{Moat/Asymptotic.lean}, \code{Moat/Leading.lean}, \code{Moat/Differences.lean}; \code{Moat/LarchAttain.lean} (\code{Larch.attain}), \code{Moat/FourBillResult.lean} (\code{FourBill.result}), \code{Moat/BoughTransport.lean} (\code{Bough.Room.transport}), \code{Moat/CanopyHard.lean}, \code{Moat/CanopyUpper.lean}, \code{Moat/CanopyTangent.lean}, \code{Moat/CanopyResult.lean} (\code{sharp_additive_upper}, \code{sharp_residual_floor}) \\
\S\ref{sec:lower-hard} & Iterated-log bounds, axial concentration, hard-core lower & \code{Moat/SecondResult.lean} (\code{LT1}, \code{LT2}, \code{loglog}); \code{Moat/FacetConcentration.lean} (\code{Facet.power_concentration}, \code{Facet.depleted}), \code{Moat/FloretCanonical.lean}, \code{Moat/MallowJoin.lean}, \code{Moat/MallowResult.lean}, \code{Moat/CarawayPick.lean}, \code{Moat/CarawayLower.lean} (\code{quartet_additive_lower}), \code{Moat/CarawayHard.lean} (\code{hard_additive}, \code{hard_mk1}) \\
\S\ref{subsec:compression}--\ref{subsec:finite-lower} & Contact-field compression and sharp finite-\(u\) lower & \code{Moat/Compress.lean} (\code{Crush.high}, \code{Crush.part}), \code{Moat/NettleLabels.lean}, \code{Moat/NettleEnergy.lean}, \code{Moat/NettleSelect.lean} (\code{Nettle.select}, \code{Nettle.tight}); \code{Moat/SpruceResult.lean}, \code{Moat/SeaweedResult.lean}, \code{Moat/YuccaResult.lean}, \code{Moat/FigCanonical.lean}, \code{Moat/QuinceCanonical.lean}, \code{Moat/QuincePick.lean}, \code{Moat/QuinceLower.lean} (\code{sharp_additive_lower}), \code{Moat/SharpAdditive.lean} (\code{additive}, \code{af14}, \code{mk1}), \code{Moat/EnergyExpansion.lean} (\code{energy_expansion}) \\
\S\ref{subsec:contact} & Sequential filter, variational secants, contact limit & \code{Moat/ContactSpec.lean} (\code{Contact.dilute}, \code{Contact.response}, \code{Spec.AF3}), \code{Moat/DoubleLimit.lean} (\code{Contact.gap_iff}), \code{Moat/Secants.lean} (\code{Contact.ground_slope}, \code{Contact.pairs_anti}, \code{Contact.pair_bound}), \code{Moat/Partitions.lean} (\code{Contact.contact_of_finite}, \code{Contact.finite_of_contact}, \code{Contact.contact_iff_finite}) \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Dual-kernel and specification-comparison verification record}\label{subsec:verif-record}

All 2,250 Lean source files and build-configuration files in \code{moat-energy-lean} are byte-for-byte identical to the isolated Linux verification package tested on x86-64 Linux against Lean~4.36.0 (\code{611c117bfaf7}) and Mathlib~v4.36.0 (\code{fc4f59e577fe}) inside Bubblewrap~0.12.0 cgroup~v2 scopes capped at 32~GiB RAM (16~vCPU for build, export, and kernel phases; 6~vCPU for protected-statement, Verso-render, and local-CLI check scopes). Raw logs for the protected-statement, Comparator, \code{con-ron}, NanoDa, Verso, local-CLI, static, and recount checks are archived under \path{docs/verification/}, while the clean-build, \code{Solution}-export, modular \code{con-ron}, and full axiom-audit timings are summarized in \path{docs/Verification.md}:
\begin{enumerate}
  \item \emph{Protected specification export and clean proof build.} Building and exporting the isolated \code{Challenge.lean} specification completed in 8.236~s total (1.644~s build, 0.034~s source-dependency check, 6.558~s export; 176,606,903-byte export, SHA-256 \code{da35344b...}, logged in \path{canonical-2.log}). In the summary record, building all 2,249 local \code{Solution} modules from an empty \code{.lake/build} directory took 1,727.211~s across 11,540 Lake jobs (11.96~GiB cgroup peak), and exporting \code{Solution} took 30.466~s (729,499,020 bytes, SHA-256 \code{4d4c483a...}).
  \item \emph{Independent specification comparison and multi-kernel replay.} Lake Comparator with Lean's default kernel accepted all eight comparison targets in 137.464~s (2.29~GiB cgroup peak, \path{comparator-1.log}). Replaying the identical \code{Solution} export through the independent external checker \code{con-ron} (\code{v4.37.0-rc2}, \code{--verified}, Linux SHA-256 \code{ef724495...}) accepted all 66,414 declarations on the first pass in 19.205~s with the default 8~MiB stack (0.69~GiB cgroup peak, \path{con-ron-1.log}). An advisory NanoDa replay accepted the same export in 24.965~s (\path{nanoda-1.log}). The sum of individual core phase durations excluding NanoDa is 1,922.582~s (9.71\% of the 19,800~s Palomar budget; 1,947.547~s including NanoDa; Comparator and \code{con-ron} overlapped in wall-clock execution).
  \item \emph{Additional standalone verification checks.} Ordinary local CLI invocation (\code{lake comparator --config comparator.json}) passed in 181.746~s (\path{local-cli-1.log}). In the summary record, modular \code{con-ron} replay with \code{--verified}, \code{--olean}, and \code{--modular} accepted all 7,483 modules, 32,824 dependency edges, and 543,318 declarations in 1,423.564~s, and an extended axiom audit confirmed across 7,672 declaration queries (187.869~s, recounted in \path{verify-recount.log}) that only \code{[propext, Classical.choice, Quot.sound]} occur. Isolated Verso rendering of \code{Challenge.lean} produced 73 artifact files totaling 2,041,668 bytes (of which the two HTML files total 767,856 bytes; 8/8 targets audited) in 65.409~s (\path{render-1.log}). Offline manifest validation (\path{scripts/check.py --manifest}) and static \code{PalomarSubmission} metadata, source, and author-registry contract checks (\path{registry.log}) all passed with zero errors.
\end{enumerate}

\par\smallskip\noindent\emph{Scope of verification.}\enspace
Machine verification certifies the exact logical validity of the eight comparison targets in \code{comparator.json} (matching the independent statements in \code{Challenge.lean} against the proofs in \code{Solution.lean}) and of the additional proved declarations in the \code{Solution} closure under Lean's three standard axioms. These checks represent a local self-assessment rather than independent human peer review or registry acceptance; the correspondence between the formal declarations and the English prose, proof sketches, physical interpretations, and illustrative figures in Sections~\ref{sec:intro}--\ref{sec:discussion} rests on human and mathematical audit rather than machine certification.

\end{document}